\documentclass[11pt,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,booktabs}
\usepackage[letterpaper,textwidth=6.04in,textheight=8.78in,
            hcentering,top=1.07in,headheight=14pt,headsep=17pt,footskip=24pt]{geometry}
\ifXeTeX
  \usepackage[mathrm=sym,mathit=sym,mathbf=sym,mathsf=sym,mathtt=sym]{unicode-math}
\fi
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{16,55,90}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 bookmarksopen=false,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Sharp approximation of constants by additive functions on reflected primes},
 pdfsubject={Probabilistic number theory and sieve methods},pdfauthor={Changlong Du, Zixi Li, Zhe Lu, Yu Peng, Bokai Zhang},
 pdfkeywords={additive functions, shifted primes, best approximation, sieve methods}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{tool}{Convolution estimate}
\newtheorem*{transfer}{Event transfer}
\newtheorem*{selberg}{Selberg upper bound}
\newtheorem{phase}{Lemma}[theorem]

\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\Q}{\mathcal Q}
\newcommand{\B}{\mathcal B}
\newcommand{\D}{\mathcal D}
\newcommand{\J}{\mathcal J}
\newcommand{\I}{\mathbf 1}
\newcommand{\ee}{\mathbb E_*}
\newcommand{\Ind}{\mathrm{ind}}
\newcommand{\Sg}{\mathfrak S}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ph}{\varphi}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\weak}{\Rightarrow}
\newcommand{\xtoP}{\xrightarrow{\ \Pp\ }}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\medtitle}[1]{\smallskip\noindent\textit{#1.}\enspace}
\allowdisplaybreaks[1]
\title[Additive approximation on reflected primes]{Sharp approximation of constants by additive functions on reflected primes}
\author{Changlong Du}
\author{Zixi Li}
\author{Zhe Lu}
\author{Yu Peng}
\author{Bokai Zhang}
\hypersetup{bookmarksdepth=2}
\date{}
\subjclass[2020]{Primary 11N64; Secondary 11N13, 11N36, 41A50}
\keywords{Additive functions, shifted primes, sieve methods, best approximation.}

\begin{document}
\begin{abstract}
Let $N$ run through the even integers and let $x=N-p$ range over the
composite integers coprime to $N$ obtained from primes $N/3<p<2N/3$.
We approximate $1$ on this set by sums of real weights attached to the
distinct prime divisors of $x$ up to $\sqrt N$. The weights may depend
on the entire set and have arbitrary signs and magnitudes. For each
fixed $1\le r<\infty$, the least mean $r$th power of the absolute
error is asymptotic to $\E|G|^r/(\log\log N)^{r/2}$, where $G$ is
standard normal. For $1<r<\infty$ we identify the normalized error of
every asymptotically optimal family in $L^r$. We also treat convex
losses and obtain sharp asymptotics
and stability for exact balancing with asymmetric bounds on the
weights. The main arithmetic step rules out
approximation in probability by prime sets of bounded reciprocal mass.
We give two proofs of this step.
\end{abstract}
\maketitle
\markboth{C. Du, Z. Li, Z. Lu, Y. Peng, and B. Zhang}{Additive approximation on reflected primes}

\begingroup
\hypersetup{linkcolor=black}
\linespread{1.22}\selectfont
\tableofcontents
\endgroup
\clearpage

\section{The approximation problem}\label{sec:intro}

Reflect each prime $p$ in the middle third of $[0,N]$ about $N/2$,
and write $x=N-p$ for the resulting \emph{reflected prime}.
Every composite $x$ has a prime divisor up to $\sqrt N$. Can we
assign real weights to these primes so that the weights on each
row add up to nearly one? Even after seeing the full sample, how
much can we improve on equal weights?

\subsection{Equal weights and the optimization problem}
Let $N$ be even. Write
\[
 L=\log N,\qquad t=\log L,\qquad I=(N/3,2N/3),\qquad
 P=\#\{p\in I:p\text{ prime}\}.
\]
Here and below logarithms are natural. Define
\begin{align*}
 U&=\{x\in I\cap\Z:(x,N)=1,\ x\text{ composite},\ N-x\text{ prime}\},\\
 \Q&=\{q\le\sqrt N:q\text{ prime},\ q\nmid N\}.
\end{align*}
For $q\in\Q$ let $D_q(x)=\I_{q\mid x}$ and $\pi_q=1/(q-1)$. For a
vector $a\in\R^{\Q}$ put
\[
 K_a(x)=\sum_{q\in\Q}a_qD_q(x),\qquad
 Z_N(x)=\frac1{\sqrt t}\sum_{q\in\Q}(D_q(x)-\pi_q).
\]
A prime is counted only once. We use $\E$, $\Pp$ and
$\norm{\cdot}_r$ for the uniform law on $U$ and its $L^r$ norm.
Lemma~\ref{lem:small} gives $|U|/P=1+O(t/L)$. All limits are through
even integers, with no exceptional set of centers. An intercept
would give an exact fit. Without one, homogeneity reduces every
nonzero constant target to~$1$.

Write $\omega_{\Q}=\sum_{q\in\Q}D_q$ and
$B_N=\sum_{q\in\Q}\pi_q\sim t$. The weight $1/B_N$ gives the
fit $\omega_{\Q}/B_N$. For general $a$ denote the normalized error
by $R_N$ and for this particular fit by $S_N$. Thus
\[
 R_N=\sqrt t(K_a-1),\qquad
 S_N=\sqrt t\,(\omega_{\Q}/B_N-1)=\frac{t}{B_N} Z_N .
\]
The Erd\H{o}s--Kac phenomenon \cite{EK,Hal} suggests that $S_N$
should be asymptotically standard normal. We verify this, with
convergence of all fixed absolute moments, in
Section~\ref{sec:gauss}. Our first result says that even a choice
of signed weights adapted to all the rows cannot improve the
leading term of the loss.

\begin{theorem}[Best approximation]\label{thm:main}
Let $G$ be standard normal. For each fixed real $1\le r<\infty$,
\begin{equation}\label{eq:main}
 \inf_{a\in\R^{\Q}}\frac1P\sum_{x\in U}|K_a(x)-1|^r
   =\frac{m_r+o(1)}{t^{r/2}},\qquad
 m_r=\E|G|^r=\frac{2^{r/2}\Gamma((r+1)/2)}{\sqrt\pi}.
\end{equation}
The optimization is over all real vectors, chosen separately for each
$N$ with full knowledge of $U$. In particular $m_1=\sqrt{2/\pi}$ and
$m_2=1$.
\end{theorem}

\begin{theorem}[Stability]\label{thm:stable}
If $1<r<\infty$ is fixed and $a=a(N)$ attains the right side of
\eqref{eq:main} up to $o(t^{-r/2})$, then
\begin{equation}\label{eq:stab}
 \norm{\sqrt t(K_a-1)-Z_N}_r\longrightarrow 0 .
\end{equation}
In particular the normalized residual converges in law to $G$.
\end{theorem}

The stability assertion concerns the fitted values. Linear dependencies
or rarely used columns can make the coefficients themselves unstable.
At $r=1$ the space lacks uniform convexity. We obtain a sign
constraint in Section~\ref{sec:convex}, leaving $L^1$ stability
of the fitted values open.

Let $A=(D_q(x))_{x\in U,q\in\Q}$. With the \emph{sum} convention
for the finite-dimensional norm, linear programming duality gives
\[
 \min_a\norm{\mathbf1-Aa}_{\ell^1}
  =\max\{\langle w,\mathbf1\rangle:\norm{w}_\infty\le1,\
                         A^{\mathsf T}w=0\}.
\]
At equality each nonzero primal error $1-K_a(x)$ fixes the sign
and magnitude of $w_x$. Since equal weights are asymptotically
optimal, this suggests the profile $-\sgn Z_N$ for the maximizers.

\begin{theorem}[Absolute loss and exact balance]\label{thm:dual}
With $A$ as above,
\begin{equation}\label{eq:dual}
 \max_{\substack{w\in[-1,1]^U\\ A^{\mathsf T}w=0}}
             \sum_{x\in U}w_x
     =\left(\sqrt{2/\pi}+o(1)\right)\frac{P}{\sqrt t}.
\end{equation}
An optimizer can be chosen with at most $\rank A$ coordinates in
$(-1,1)$. Every feasible sequence achieving the leading term satisfies
\[
           \E|w_x+\sgn Z_N(x)|\longrightarrow0 .
\]
Here $\sgn 0=0$. In both balance problems, $A^{\mathsf T}w=0$
means $\sum_{x\in U}w_xD_q(x)=0$ for every $q\in\Q$, with no
normalizing factor.
\end{theorem}

A separate lower bound precludes concentration of the error on a
vanishing fraction of the rows.

\begin{theorem}[Positive proportion]\label{thm:prop}
There are absolute constants $c_1,c_2>0$ such that, for every
sufficiently large even $N$ and every $a\in\R^{\Q}$,
\[
     \#\{x\in U:|K_a(x)-1|>c_1/\sqrt t\}\ \ge\ c_2 P .
\]
The proof gives no effective values for $c_1,c_2$ or the threshold
on $N$.
\end{theorem}

There is a simple restriction on these constants. Along a sequence
on which the least prime $q_0\nmid N$ is fixed, take $a=e_{q_0}$.
The fraction of rows with zero error tends to $1/(q_0-1)$ by
\eqref{eq:one}. Thus $c_2\le 1-1/(q_0-1)$ on this sequence,
and in particular $c_2\le1/2$ by taking $3\nmid N$.

The arithmetic obstacle is already visible without a prescribed
rate of approximation. We call a family of supports \emph{sparse}
if its reciprocal mass stays bounded. Since $q\ge3$, the weights
$1/q$ and $\pi_q$ give equivalent notions of bounded mass.

\begin{theorem}[No sparse approximation]\label{thm:sparse}
Let $\B\subseteq\Q$ vary with $N$ and satisfy
$\sum_{q\in\B}\pi_q\le M$ for some fixed $M$. There is no sequence
of increasing even integers and real coefficients $a_q$ for which
\begin{equation}\label{eq:forbid}
                   \sum_{q\in\B}a_q D_q\xtoP1.
\end{equation}
\end{theorem}

If one could show that a positive fraction of the rows miss every
prime in $\B$, this theorem would follow at once. A direct lower
sieve based on the usual level $1/2$ does not supply such a bound
uniformly for the supports allowed here. Both proofs below instead
exploit the requirement that the sum have the \emph{same} limiting
value on almost all rows.

\subsection{The cutoff and Goldbach representations}
For a prime $p\in I$, a common factor of $N-p$ and $N$ forces
$p=N/2$, in which case $x=p$ is prime. On the coprime rows the
columns with $q\mid N$ vanish. For large $N$, an $x$ in the interval
is larger than $\sqrt N$, so on these rows compositeness is
equivalent to $\omega_{\Q}(x)>0$. Write $r^*(N)$ for the number of
ordered Goldbach representations with first prime in $I$. Since
$K_a$ vanishes on each prime complement,
\[
 \sum_{\substack{p\in I\\p\ {\rm prime}}}|1-K_a(N-p)|^r
   =r^*(N)+\sum_{x\in U}|1-K_a(x)|^r .
\]
By Lemma~\ref{lem:pairs}, $r^*(N)\ll Pt/L=o(Pt^{-r/2})$ for
every fixed $r$. Including these rows leaves the leading loss
unchanged. In particular the lower bound in Theorem~\ref{thm:main}
gives no lower bound for $r^*(N)$.

Why stop at $\sqrt N$? For a variable cutoff $y$ consider the
weights $\log q/L$ and denote the resulting fit by $K_{\log,y}$.
A row $x\in U$ is odd and composite, so its largest prime factor
$P^+(x)$ is at most $x/3<2N/9$. At any $y\ge\sqrt N$ at most one
prime factor exceeds $y$. With $\operatorname{rad}x$ the product
of the distinct prime divisors and $V(x)=\log(x/\operatorname{rad}x)$,
\begin{equation}\label{eq:logfit}
 1-K_{\log,y}(x)
 =\frac{\log(N/x)+V(x)+\I_{P^+(x)>y}\log P^+(x)}{L}.
\end{equation}
The term $V$ accounts for multiplicities and has bounded moments of
every fixed order (Section~\ref{sec:arith}). At $y\ge2N/9$ this
gives mean $r$th power loss $O_r(L^{-r})$. At $y=\sqrt N$ the
missing factor costs at least $1/2$ on a proportion at least
$1/2-o(1)$ of the rows by Lemma~\ref{lem:large}.

\subsection{An independent benchmark}
Replace $D_q$ temporarily by independent Bernoulli variables $B_q$ of
means $\pi_q$. With $S=\sum_q\pi_q/(1-\pi_q)=\sum_q1/(q-2)$ and
$m=\sum_q a_q\pi_q$, Cauchy's inequality gives
\[
 \E_{\Ind}\Big(\sum_q a_qB_q-1\Big)^2
  =(m-1)^2+\sum_q a_q^2\pi_q(1-\pi_q)
  \ \ge\ (m-1)^2+\frac{m^2}{S}.
\]
The minimum is $1/(1+S)\sim 1/t$, attained at
$a_q=((1+S)(1-\pi_q))^{-1}$. The same leading constant holds in
\eqref{eq:main} despite genuine dependence among the columns. For
example, at most two distinct primes in $(N^{1/3},\sqrt N]$ can
divide any $x\in U$. The independent count in that interval tends to
a Poisson variable of mean $\log(3/2)$, by Mertens' theorem and
$\sum_{q>N^{1/3}}\pi_q^2=o(1)$. Thus even the total variation
distance between the two full vectors stays bounded away from zero.

This calculation is also the Selberg $\Lambda^2$ minimization with
support $\{1\}\cup\Q$, local densities $\pi_q$ and coefficient $1$
at the unit divisor. Its denominator is $1+S$. In the arithmetic
problem, Theorem~\ref{thm:main} and the Goldbach identity give
minimum $(1+o(1))P/t$ for the corresponding sum of squares over
all primes in $I$. This first-order equality does not estimate the
individual correlations at moduli near $N$.

\subsection{Context and scope}
The Kubilius model and the Tur\'an--Kubilius inequality
\cite{Kub,EllTK} relate additive functions to sums of independent
variables. In the dual formulation one controls a quadratic sum of
correlations with the centered divisibility indicators by the
squared norm of a test function. Here we need a \emph{lower} bound
on the distance to a whole span. Estimates of size alone do not
identify its leading constant. Hildebrand \cite{HilVar,Hil}
studied the variance and moments about constants on the integers.
At the square-root cutoff a direct floor-count argument suffices
for the quadratic problem on integers (Section~\ref{sec:directions}).
For reflected primes the analogous pair count involves primes in a
single progression modulo $qq'$, possibly as large as $N$.

Alladi \cite{All} treated moments on shifted primes under hypotheses
on the additive function. Following Ruzsa's work on concentration
\cite{Ruz}, Elliott \cite[Theorem~2]{EllAnn} studied precisely the
arguments $N-p$ for $p<N$, uniformly in the additive function.
See also \cite{Ell}. A logarithmic slope in the concentration
parameter allows for functions close to a multiple of $\log x$,
as in \eqref{eq:logfit}. But for a function supported on $\B$,
choosing slope zero gives $Y(N)\le4+\sum_{q\in\B}1/q$ in Elliott's
notation, even after arbitrary rescaling. An upper bound of order
$Y(N)^{-1/2}$ alone then need not separate the concentration
probability from one.

For probabilistic models of small prime factors, see Ford \cite{For}
and Gorodetsky \cite{Gor}. Correlations in a restricted region of
exponent space are discussed by Bharadwaj and Rodgers
\cite[Lemma~8]{BR}. Here the coefficients can be unbounded and
adapted to the full sample, and products of just two allowed primes
can approach $N$. Our proof uses distribution in progressions only
below the square root. Rounding fractional coordinates in
\eqref{eq:dual} need not preserve the constraints.

\subsection{Proof outline}
Consider a sequence with $\E|R_N|^r=O(1)$. Pick $A_0$ large enough
that $\Pp(|R_N|\le A_0)\ge9/10$. Section~\ref{sec:arith} transfers
events of probability at least $1/2+\kappa$ to events of positive
probability in the independent model. Applying concentration there
to $b_q=\sqrt t\,a_q$ gives
\[
 \B=\{q:|b_q|>2A_0\},\quad c_q=b_q\I_{q\notin\B},\qquad
 \sum_{q\in\B}\pi_q+\sum_q c_q^2\pi_q=O(1).
\]
Split the residual exactly as
\[
 \begin{aligned}
 R_N&=Y_N+H_N, & Y_N&=\sum_q c_q(D_q-\pi_q),\\
 d_N&=\sqrt t-\sum_q c_q\pi_q, &
 H_N&=\sum_{q\in\B} b_qD_q-d_N .
 \end{aligned}
\]
The bounded part $Y_N$ has bounded moments, so $H_N$ is tight.
If $|d_N|$ escaped to infinity, division by $d_N$ would contradict
Theorem~\ref{thm:sparse}. Thus $d_N=O(1)$, forcing
$\sum c_q\pi_q/\sqrt t\to1$.

Sections~\ref{sec:dom} and \ref{sec:sparse} prove the sparse
obstruction. Forcing selected prime factors with product just below
$\sqrt N$ leaves a common limiting distribution for the remaining
weights modulo $2\pi$. Each attainable sum of the selected weights
requires a distinct atom of mass at least $1/4$ in this distribution.
Theorem~\ref{thm:prop} follows in Section~\ref{sec:sparse}.

In any integrable joint limit $(G,Y,H,R)$, Sections~\ref{sec:gauss}
and \ref{sec:clusters} give
\[
 \E[Y\mid G]=G,\qquad \E[H\mid G]=\E H,\qquad
 \E[R\mid G]=G+\E R .
\]
The second identity must allow for arbitrarily large coefficients
whose contributions cancel. Section~\ref{sec:finish} applies
conditional Jensen and minimizes over the remaining translation.
Section~\ref{sec:convex} treats general convex losses and asymmetric
balance. Section~\ref{sec:directions} discusses variants.
Appendix~\ref{app:alt} uses complementary divisors to give a second
proof of the sparse obstruction and an independent route to the
quadratic results. Appendix~\ref{app:examples} describes the exact
finite checks and the scope of the Lean formalization, which
excludes the arithmetic limit theorems.

\section{Arithmetic estimates and concentration}\label{sec:arith}

\subsection{Notation}
We use two normalizations of sums over $U$. For any $F$ on $U$,
\[
 \ee F=\frac1P\sum_{x\in U}F(x),\qquad
 \E F=\frac P{|U|}\ee F.
\]
Only $\E$ is a probability average. The first normalization keeps
the main term for a nontrivial modulus free of the loss from
discarding prime complements. We give the conversion factor in
Lemma~\ref{lem:small}. In sums without a range, $q$ runs through $\Q$.
Put $u_m=\log(m)/L$ for $m\ge1$. For squarefree $d$ coprime to $N$
put $\pi_d=1/\ph(d)$,
consistent with $\pi_q=1/(q-1)$. This is the density suggested by
the single reduced class $p\equiv N\bmod d$. We use
\[
 X=N/3,\quad
 H(b)=\prod_{\substack{\ell\mid b\\\ell>2}}\frac{\ell-1}{\ell-2},
 \quad
 \sigma_0=2\prod_{\ell>2}\left(1-\frac1{(\ell-1)^2}\right),
 \quad \Sg(b)=\sigma_0 H(b).
\]
The products here and in the proof are over primes $\ell$. We use
$\Sg(b)$ only for even $b$. We have $H(b)\asymp b/\ph(b)\ll
\log\log(3b)$ by comparison of Euler factors and Mertens' theorem.
Throughout, implied constants can depend on fixed exponents and
fixed mass bounds.

\subsection{Tools from sieve theory}\label{sec:tools}
Write $\Pi(z;d,a)$ for the number of primes up to $z$ in the
reduced class $a\bmod d$. We use the following forms of the
Brun--Titchmarsh and Bombieri--Vinogradov inequalities
\cite{Bomb,IK,Sieve}. For $z>d$,
\[
 \Pi(z;d,a)\ll\frac{z}{\ph(d)\log(z/d)}.
\]
For each $A>0$ there is a $C_A$ such that
\begin{equation*}
 \sum_{d\le\sqrt N/L^{C_A}}\max_{(a,d)=1}\sup_{2\le z\le N}
 \left|\Pi(z;d,a)-\frac{\operatorname{Li}(z)}{\ph(d)}\right|
 \ll_A N L^{-A}.
\end{equation*}
Here $\operatorname{Li}(z)=\int_2^z\dd u/\log u$. This includes
the range $d\le N^{1/2-\eta}$ for each fixed $\eta>0$. We retain
the full logarithmic range for Section~\ref{sec:quad}.

The one-sided convolution theorem we need is in the tradition of
Motohashi \cite{Mot}. See especially Bombieri
\cite[Theorem~22]{Bomb} and \cite[Theorem~16]{Tao}. Since one factor
will encode a test selected from the sample, we prove the precise
bounded-coefficient version here.

\begin{tool}
Fix $\sigma>0$. Suppose $M_1M_2\asymp N$, $M_i\ge N^\sigma$,
and $\alpha_m,\beta_n$ are supported on $m\le M_1,n\le M_2$
and bounded in absolute value by a fixed constant. Suppose for every
fixed $D,H>0$, uniformly for $r\le L^D$, $(v,r)=1$ and
$1\le s\le N$, that
\[
 \left|\sum_{\substack{n\equiv v\bmod r\\(n,s)=1}}\beta_n
 -\frac1{\ph(r)}\sum_{(n,rs)=1}\beta_n\right|
     \ll_{D,H}M_2 L^{-H}.
\]
There is no distribution hypothesis on $\alpha$. For each $A>0$
and sufficiently large $B=B(A)$, with $Q=\sqrt N/L^B$,
\begin{equation*}\tag{BV}\label{eq:bilinear}
 \sum_{l\le Q}\max_{(v,l)=1}
 \left|\sum_{mn\equiv v\bmod l}\alpha_m\beta_n
 -\frac1{\ph(l)}\sum_{(mn,l)=1}\alpha_m\beta_n\right|
 \ll_{A,\sigma} N L^{-A}.
\end{equation*}
The bound also depends on the fixed constants in the hypotheses.
\end{tool}
\begin{proof}
Character orthogonality cancels the principal character. Each
remaining character modulo $l$ is induced by a primitive character
of conductor $r>1$. Write $l=rs$ and put
$A_s(\chi)=\sum_{(m,s)=1}\alpha_m\chi(m)$, with $B_s(\chi)$
defined from $\beta$ in the same way. Since
$\ph(rs)\ge\ph(r)\ph(s)$, the left side is at most
\[
 \sum_{s\le Q}\frac1{\ph(s)}
 \sum_{1<r\le Q/s}\frac1{\ph(r)}
       \sum_{\chi\bmod r}^{*}|A_s(\chi)B_s(\chi)| ,
\]
where the star restricts to primitive characters. For $r\le L^D$
the hypothesis gives $|B_s(\chi)|\ll r M_2 L^{-H}$ by summing over
reduced residues against $\chi$. The corresponding inner two sums
are $O(NL^{2D-H})$.

For $R<r\le2R$ with $R\ge L^D$, the multiplicative large sieve
\cite{Bomb,IK} gives
\[
 \sum_{r\le2R}\frac r{\ph(r)}
      \sum_{\chi\bmod r}^{*}|A_s(\chi)|^2
 \ll (R^2+M_1)M_1 ,
\]
and likewise for $B_s$. By Cauchy's inequality the contribution of
this block to the inner two sums is
\[
 \ll\frac{\sqrt{M_1M_2(M_1+R^2)(M_2+R^2)}}{R}
 \ll \frac NR+\sqrt N\big(\sqrt{M_1}+\sqrt{M_2}+R\big).
\]
There are $O(L)$ blocks and $\sum_{s\le Q}1/\ph(s)\ll L$.
Take $D,B>A+3$ and $H>A+2D+3$, using $M_i\ll N^{1-\sigma}$.
\end{proof}

\begin{selberg}
Suppose squarefree moduli formed from a finite set of sieving
primes carry multiplicative local densities $g$ with
$0<g(\ell)<1$. On any finite divisor-closed support $\mathcal D_0$
containing $1$, put $h_g(\ell)=g(\ell)/(1-g(\ell))$ and extend
multiplicatively. For $G_0=\sum_{d\in\mathcal D_0}h_g(d)$,
\[
 \min_{\rho_1=1}
 \sum_{d,e\in\mathcal D_0}\rho_d\rho_e g([d,e])=G_0^{-1}.
\]
There is a minimizer with
$|\rho_d|\le\prod_{\ell\mid d}(1-g(\ell))^{-1}$.
\end{selberg}
\begin{proof}
Set $z_l=\sum_{d\in\mathcal D_0,\,l\mid d}\rho_d g(d)$.
The identity $1/g((d,e))=\sum_{l\mid(d,e)}1/h_g(l)$ turns the
form into $\sum_l z_l^2/h_g(l)$, and inversion gives
$\sum_l\mu(l)z_l=1$. Cauchy's inequality gives the minimum at
$z_l=\mu(l)h_g(l)/G_0$. Inverting once more gives
$|\rho_d|g(d)\le h_g(d)$, as asserted.
\end{proof}
For nonnegative weights of total mass $W$, suppose the weight of
objects meeting all congruence conditions at primes dividing $l$
is $Wg(l)+r_l$. Squaring the divisor sum of the minimizing $\rho_d$
majorizes the indicator of meeting none of the conditions. The
sifted weight is therefore at most
$W/G_0+\sum_{d,e}|\rho_d\rho_e r_{[d,e]}|$. This is the Selberg
upper bound in the form used below \cite{HR,Sieve}.

\subsection{Two prime counts and local statistics}
\begin{lemma}[Two linear forms]\label{lem:pairs}
For $(b,N)=1$ and $Y=N/b\ge N^\nu$, with $\nu>0$ fixed,
\begin{align}
 \#\{r:br\in I,\ r,\ N-br\text{ prime}\}
  &\ll_\nu \frac{N}{bL^2}\Sg(N)H(b) \notag\\
  &\ll_\nu \frac{N}{L^2}\frac{N}{\ph(N)}\frac1{\ph(b)} .
 \label{eq:pairs}
\end{align}
\end{lemma}
\begin{proof}
On the interval $Y/3<r<2Y/3$ sieve by the primes $\ell\le
Y^{1/100}$ for which $\ell\mid r(N-br)$. The forbidden proportion
$g_\ell$ is $1/\ell$ if $\ell\mid Nb$ and $2/\ell$ otherwise.
In particular $g_2=1/2$. Both primes being counted exceed the
sieving limit. The Selberg square with support $d\le D=Y^{1/10}$
has main term at most the interval length divided by
\[
 \sum_{\substack{d\le D\\d\ \mathrm{squarefree}\\
                  \ell\mid d\ \Rightarrow\ \ell\le Y^{1/100}}}
           \prod_{\ell\mid d}\frac{g_\ell}{1-g_\ell}.
\]
The preceding Selberg bound gives coefficients of
absolute value at most $\prod_{\ell\mid d}(1-g_\ell)^{-1}\le d$.
Even bounding the discrepancy for the integer count in each pair
of sieve terms by their least common multiple gives an error
$O(D^6)$.
The exponents here are flexible. We need $D^6=o(Y/\log^2 Y)$
and a mean logarithm in the next calculation well below $\log D$.

Under the probability obtained by normalizing the unrestricted
Euler product in the denominator, the mean of $\log d$ is
$\sum_{\ell\le Y^{1/100}}g_\ell\log\ell\le .02\log Y+O(1)$.
At least half of the mass remains below $D$. The reciprocal product
is $\prod(1-g_\ell)\ll \Sg(N)H(b)/\log^2 Y$, by Mertens' theorem
and the correction $(\ell-1)/(\ell-2)$ at each odd prime dividing
$Nb$. This proves \eqref{eq:pairs}.
\end{proof}

\begin{lemma}[Local statistics]\label{lem:small}
We have $P\sim X/L$ and $|U|/P=1+O(t/L)$. For any fixed $\eta,A>0$,
\begin{equation}\label{eq:bv}
 \sum_{\substack{1<d\le N^{1/2-\eta}\\(d,N)=1,\ d\ \mathrm{squarefree}}}
      \left|\ee\I_{d\mid x}-\pi_d\right|\ll_{\eta,A} L^{-A}.
\end{equation}
For $(d,N)=1$ and $d\le N^{1-\nu}$, $\nu>0$ fixed, one has
$\E\I_{d\mid x}\ll_\nu 1/\ph(d)$. In particular,
\begin{equation}\label{eq:one}
 B_N=\sum_{q\in\Q}\pi_q\sim t,\qquad
 \sum_{q\in\Q}|\E D_q-\pi_q|=o(1).
\end{equation}
\end{lemma}
\begin{proof}
The prime number theorem gives $P\sim X/L$. A prime $p\in I$
dividing $N$ must equal $N/2$, and then $x=p$. All prime
complements together cost $O(Pt/L)$ by \eqref{eq:pairs} with $b=1$.
For $1<d\le\sqrt N$ a prime complement in $I$ cannot be
divisible by $d$. Thus the count in \eqref{eq:bv} is exactly the
number of primes $p\in I$ in the reduced class $N\bmod d$.
Bombieri--Vinogradov at the two endpoints and partial summation
give \eqref{eq:bv}. Replacing the logarithmic integral over $I$ by
$P$ costs an arbitrarily large power of $L$ in the denominator by
the prime number theorem with its classical remainder. In particular,
for any $A>0$, the estimate in \eqref{eq:bv} remains valid with
$d\le\sqrt N/L^{C'_A}$ for a suitable $C'_A$, by increasing the
saving before division by $P$.

The pointwise bound follows from Brun--Titchmarsh. The sum of
$1/q$ over primes dividing $N$ is $O(\log(2t))$, by splitting at
$L^2$. This proves the first part of \eqref{eq:one}. For the second,
use $P/|U|=1+O(t/L)$ in \eqref{eq:bv} for $q\le N^{1/2-\eta}$.
The change of normalization costs $O(t B_N/L)=O(t^2/L)$.
In the remaining band Brun--Titchmarsh and Mertens' theorem give
$O(\eta)+o(1)$ for $0<\eta<1/8$. Let $\eta\downarrow0$.
\end{proof}

For later use, if $\B\subset\Q$ has $\sum_{q\in\B}\pi_q\le M$,
then $J_{\B}=\sum_{q\in\B}D_q$ has
\begin{equation}\label{eq:Jmom}
                 \E J_{\B}^{\,k}\ll_{k,M}1 \qquad (k=1,2,\ldots).
\end{equation}
Indeed, primes above $N^{1/(4k)}$ contribute at most $4k$ per row.
For the other primes expand the moment and use \eqref{eq:bv} for
the product of the distinct primes. A fixed product has at most
$O_k(1)$ representations in this expansion.
The cutoff $N^{1/(4k)}$ keeps every product of $k$ small factors
below level $1/2$, with room to spare.

\medtitle{The cost of repeated factors}
In \eqref{eq:logfit}, $\E e^{V(x)/4}=O(1)$. Indeed
$e^{V(n)/4}=\sum_{d\mid n}g_0(d)$ with $g_0$ multiplicative,
$g_0(q)=0$ and $0\le g_0(q^j)\le q^{(j-1)/4}$ for primes $q$ and
$j\ge2$, by taking consecutive differences at prime powers.
Hence $\sum_d g_0(d)d^{-3/4}<\infty$, since the first nonconstant
Euler term is $O(q^{-5/4})$. For $d\le\sqrt N$ use
Lemma~\ref{lem:small} and $\ph(d)\gg d^{3/4}$ to sum the
expectations, ignoring $d$ with $(d,N)>1$, which give zero. For
larger $d$ use $\Pp(d\mid x)\ll L/d$, at a total cost
$O(LN^{-1/8})$. This proves the moment assertion and, for fixed
$r\ge1$ and $y\ge\sqrt N$, gives
\[
 \E|1-K_{\log,y}|^r
      \le O_r(L^{-r})+\Pp(P^+(x)>y),
\]
since the error always lies in $[0,1]$.

\subsection{A comparison on rows with a large prime factor}
Write $P^+(x)$ for the largest prime factor, with $P^+(1)=1$.

\begin{lemma}\label{lem:large}
Uniformly for even $N$,
\begin{equation}\label{eq:large}
        \Pp(P^+(x)>\sqrt N)\ge\tfrac12-o(1).
\end{equation}
For any event $E$ determined by $(D_q)_{q\in\Q}$,
\begin{equation}\label{eq:transfer}
 \Pp\big((D_q)_q\in E,\ P^+(x)>\sqrt N\big)
             \ll \Pp_{\Ind}\big((B_q)_q\in E\big),
\end{equation}
where the $B_q$ are independent with means $\pi_q$.
\end{lemma}
\begin{proof}
We adapt Goldfeld's logarithmic argument for shifted primes
\cite{Gold}, keeping the dependence on $N$ throughout.
By \eqref{eq:one} and Mertens' theorem,
$\E\sum_{q\in\Q}D_q\log q/L=1/2+o(1)$. Primes dividing $N$ cost
$o(1)$ in this sum, for instance by splitting at $L^2$.
The contribution of repeated factors is $O(1/L)$ by the preceding
moment bound. Since $\log x/L=1+O(1/L)$, \eqref{eq:logfit} gives
\[
 \E\left[\I_{P^+(x)>\sqrt N}\frac{\log P^+(x)}{L}\right]
     =\frac12+o(1).
\]
This proves \eqref{eq:large}. The random-integer heuristic would
predict $\int_{1/2}^1\dd u/u=\log2$ for the probability itself.
We use only the lower bound.

On those rows write $x=mr$ with $r>\sqrt N$ prime. Then $m<\sqrt N$
and $D_q(x)=D_q(m)$ for $q\in\Q$. Dividing \eqref{eq:pairs} by
$|U|\sim P\sim N/(3L)$ bounds the probability for fixed $m$ by
$O(\Sg(N)H(m)/(mL))$. Enlarge the sum over $m$
to the semigroup generated by $\Q$. Its total weight is
\[
 \sum_m\frac{H(m)}m
     =\prod_{q\in\Q}\left(1+\frac1{q-2}\right)
     \asymp \frac L{\Sg(N)} .
\]
At each $q\in\Q$ the local sum is
$1+H(q)\sum_{j\ge1}q^{-j}=1+1/(q-2)$. Its nonconstant part,
divided by the local sum, equals $1/(q-1)$, the same density as
for the reduced class $N\bmod q$. The normalized divisibilities
are independent by the Euler product. This proves \eqref{eq:transfer}.
\end{proof}

\begin{transfer}
For fixed $\kappa>0$ and sufficiently large $N$, if a pattern event
has probability at least $1/2+\kappa$ on $U$, its independent
probability is $\gg\kappa$.
\end{transfer}
\begin{proof}
Its intersection with the large-factor event has probability at
least $\kappa-o(1)$. Apply \eqref{eq:transfer}.
\end{proof}

\begin{lemma}[Concentration and splitting]\label{lem:split}
Let $b_q\in\R$, $A>0$, $u\in\R$ and assume
$\Pp_{\Ind}(|\sum_q b_qB_q-u|\le A)\ge \kappa>0$. Then
\begin{equation}\label{eq:split}
 \sum_{|b_q|>2A}\pi_q\ll\kappa^{-2},\qquad
 \sum_{|b_q|\le2A}\pi_q b_q^2\ll\kappa^{-2} A^2 .
\end{equation}
\end{lemma}
\begin{proof}
For the first estimate we use the antichain argument of
Erd\H{o}s \cite{LO} for the Littlewood--Offord problem.
Realize $B_q$ for $|b_q|>2A$ by independent activation of probability
$2\pi_q\le1$, followed by a fair coin on each active coordinate.
Condition on the active set and on all the other coordinates.
Flipping coins with negative coefficients changes the center of the
interval and leaves positive increments greater than $2A$. The
subsets that hit the interval form an antichain. Among $k$ active
coordinates their conditional probability is at most
$2^{-k}\binom{k}{\lfloor k/2\rfloor}$, as is seen by counting
initial segments of a random permutation. This bound is
$O((1+k)^{-1/2})$. With $\mu=2\sum_{|b_q|>2A}\pi_q$ the mean
number of active indices, the variance is at most $\mu$. For
$\mu\ge1$, Chebyshev bounds $\Pp_{\Ind}(k<\mu/2)$ by $4/\mu$.
Averaging gives $\kappa\ll(1+\mu)^{-1/2}$.

For the second estimate use the Fourier smoothing argument for
concentration functions \cite{Ess}.
Set $Y=\sum_{|b_q|\le2A}(b_q/A)B_q$ and
$V=\sum_{|b_q|\le2A}\pi_q(b_q/A)^2$. For $|s|\le1$, independence,
$\pi_q\le1/2$ and $1-\cos v\gg v^2$ for $|v|\le2$ give
$|\E_{\Ind} e^{isY}|\le \exp(-cVs^2)$ for an absolute $c>0$.
Since the Fourier transform of $(1-|s|)_+$ is bounded below by a
positive constant on $[-1,1]$, with the convention $e^{isv}$,
\[
 \sup_v\Pp_{\Ind}(|Y-v|\le1)
 \ll\int_{-1}^1(1-|s|)e^{-cVs^2}\dd s\ll(1+V)^{-1/2}.
\]
Conditioning on the large coefficients proves the second estimate.
\end{proof}

\subsection{Two elementary compactness arguments}\label{sec:patterns}
The following lemmas will be used both for unbounded coefficients
and in the complementary-divisor proof.

\begin{lemma}[Hitting intervals]\label{lem:hit}
Let $\lambda$ be a positive measure of total mass at most $M$ on
$\R$. A finite collection of closed bounded intervals, each of
$\lambda$-mass at least $\kappa>0$, can be met by at most $M/\kappa$
points.
\end{lemma}
\begin{proof}
Choose the smallest right endpoint, discard all intervals containing
it and repeat. Each next interval lies strictly to the right of the
previously selected point. The intervals that supplied the selected
endpoints are disjoint, so their masses sum to at most $M$.
\end{proof}

\begin{lemma}[Linear forms on count patterns]\label{lem:affine}
Suppose $V_N$ takes values in $\Z^k$, $V_N\weak V$, and the real
variables $s_N\cdot V_N-d_N$ are tight for deterministic $s_N,d_N$.
On a subsequence there are bounded $\gamma_N\to\gamma$ and
$e_N\to e$ such that
\[
 s_N\cdot V_N-d_N=\gamma_N\cdot V_N-e_N
 \quad\text{with probability }1-o(1).
\]
The limit in any joint convergence along this subsequence is
$\gamma\cdot V-e$. If $d_N=0$ one can take $e_N=e=0$. In that
case, if $s_N\cdot V_N\xtoP1$, there is a rational vector $h$
with $h\cdot V_N=1$ with probability $1-o(1)$.
\end{lemma}
\begin{proof}
Take a basis of the span of $(v,-1)$, $v\in\supp V$, from these
vectors. Each selected pattern has probability bounded away from
zero for large $N$, so tightness bounds its scalar product with
$(s_N,d_N)$. The Gram matrix of the basis is invertible. The
orthogonal projection of $(s_N,d_N)$ onto this span is therefore
bounded and has a convergent subsequence. Projection preserves the
form on every pattern of the limiting support, which carries
probability $1-o(1)$ by discrete convergence. This proves the joint
claim by continuity. If $d_N=0$ use the vectors $v$ without the last
coordinate. When the limit is $1$, the equations $h\cdot v=1$ on a
basis are consistent over the reals, hence over the rationals by
elimination. Any such solution agrees with the real solution on
the span, so works on the entire support.
\end{proof}

\section{A comparison for sparse sets of primes}\label{sec:dom}

A set $\D\subseteq\Q$ will be called sparse if its reciprocal mass
$\sum_{q\in\D}\pi_q$ is at most a fixed $M$. The set, all labels on
it and all tests of its divisibility pattern may vary with $N$.
Introduce the positive reference measure
\begin{equation}\label{eq:nu}
 \nu_N(F)=\frac1X\sum_{\substack{x\in I\cap\Z\\(x,N)=1}}
                       \Sg(Nx) F(x).
\end{equation}
This is a Goldbach singular-series weight. For an odd prime
$\ell\nmid N$, divisibility of $x$ by $\ell$ multiplies the weight
by $(\ell-1)/(\ell-2)$. The tilt changes the local probability
from $1/\ell$ to $1/(\ell-1)$ after normalization. In contrast
to the independent model in Lemma~\ref{lem:large}, this measure
retains the size restriction on a product of divisors. We can
count multiples up to $N e^{-2\sqrt L}$ because the sum defining
$\nu_N$ runs over integers, without requiring $N-x$ to be prime.
We define $h$ on odd squarefree integers by
$h(k)=\prod_{\ell\mid k}(\ell-2)^{-1}$ and put $h(k)=0$ otherwise.

\begin{lemma}[Reference moments]\label{lem:ref}
Uniformly for squarefree $d$ coprime to $N$ with $d\le N e^{-2\sqrt L}$,
\[
                \nu_N(\I_{d\mid x})=(1+o(1))\pi_d .
\]
In particular $\nu_N(1)=1+o(1)$. For each fixed $k\ge1$ and sparse
$\D$, with $d=q_1\cdots q_k$,
\begin{equation}\label{eq:ref}
 \sum_{q_1,\ldots,q_k\in\D}^{\ne}
    \big|\nu_N(\I_{d\mid x})-\pi_d\I_{d<N}\big|=o(1).
\end{equation}
The superscript $\ne$ denotes ordered tuples of distinct primes.
\end{lemma}

\begin{proof}
Write $x=dy$. On $(y,N)=1$ we have
$H(dy)=H(d)\sum_{k\mid y,(k,Nd)=1}h(k)$.
Expand this sum and the condition $(y,N)=1$ by inclusion-exclusion.
For $b\mid N$, $(k,Nd)=1$, the count of $y$ with $bk\mid y$
equals $X/(dbk)+O(1)$. On $bk\le e^{\sqrt L}$ the relative error is
$O(e^{-\sqrt L})$. Elsewhere the count is at most $N/(dbk)$.
The cutoff on $d$ leaves a factor $e^{\sqrt L}$ for $bk$ and
a second such factor to control rounding. The choice of $\sqrt L$
in these auxiliary cutoffs is flexible.
To estimate the tail insert $\log(bk)/\sqrt L$ and use
\[
 \sum_{b\mid N}b^{-1}\ll t,\qquad
 \sum_{b\mid N}\frac{\log b}{b}\ll t^2,\qquad
 \sum_{k\ge1}h(k)\frac{1+\log k}{k}\ll1 .
\]
The first two follow by Euler products and
$\sum_{\ell\mid N}(\log\ell)/(\ell-1)\ll t$. The last sum converges
absolutely. After restoring the factors in \eqref{eq:nu}, the error
is $O(t^4/(d\sqrt L))$. The main term simplifies prime by prime to
\[
 \frac{\Sg(N)H(d)}d\,\frac{\ph(N)}N
      \prod_{\ell\nmid Nd}\left(1+\frac1{\ell(\ell-2)}\right)
           =\frac1{\ph(d)}.
\]

For \eqref{eq:ref} the total product mass is at most $M^k$. In the
band $Ne^{-2\sqrt L}<d\le N$, one factor is at least $N^{1/(2k)}$.
With the others fixed, its available reciprocal mass is
$O_k(1/\sqrt L)$ by Mertens' theorem. The trivial bound
$\nu_N(\I_{d\mid x})\ll t^2/d$ suffices there, and $d>N$ has no
multiples in $I$.
\end{proof}

\begin{lemma}[Uniform comparison]\label{lem:dom}
For all $M,\eps>0$ there is $N_0(M,\eps)$ such that for every even
$N\ge N_0$, every $\D\subseteq\Q$ with $\sum_{q\in\D}\pi_q\le M$
and every $[0,1]$-valued test $F$ of $(D_q)_{q\in\D}$,
\begin{equation}\label{eq:dom}
                  \ee F\le4\nu_N(F)+\eps .
\end{equation}
\end{lemma}

The proof inserts a prime factor from a full interval, applies
\eqref{eq:bilinear} to the resulting convolution, and sieves
$N-x$ with a Selberg square of radius $R=N^{1/4-\eta}$. Products
of two sieve indices must stay below level $1/2$. Thus the factor
$L/\log R=(1/4-\eta)^{-1}$ tends to $4$ as $\eta\downarrow0$.
Its precise limit will matter in Section~\ref{sec:sparse}.

\begin{proof}
We regard $F$ as a Boolean-pattern test defined on all positive
integers. Fix $0<\delta<1/8$ and put
\[
 \J=\{q\in\Q:N^\delta<q\le N^{1/8}\},\quad
 D(x)=\sum_{q\in\J}D_q(x),\quad B=\sum_{q\in\J}\pi_q
       =\log(1/(8\delta))+o(1).
\]
The upper endpoint $N^{1/8}$ keeps the first two moments inside
\eqref{eq:bv}. Letting $\delta$ decrease makes $B$ arbitrarily large.
By Lemmas~\ref{lem:small} and \ref{lem:ref}, the integral of
$(D-B)^2$ in each of $\ee$ and $\nu_N$ is at most $B+o(1)$ for
fixed $\delta$. Replacing $F$ by $FD/B$ costs at most
$B^{-1/2}+o(1)$ in either integral. Now replace the latter test on
the coprime sample by
\[
 a(x)=\I_{x\in I}\I_{(x,N)=1}
       \frac1B\sum_{\substack{q\in\J\\ q\mid x}} F(x/q).
\]
A summand can change only for $q\in\D\cap\J$. The change of either
integral is $O(M/B)+o(1)$, by the first moment bounds. This leaves
the \emph{entire} prime interval $\J$ available to a convolution
estimate, even for a test chosen after inspecting the sample.

\medtitle{Distribution of the convolution}
Fix $\eta>0$. For any $H_0>0$ we claim that
\begin{equation}\label{eq:conv}
 \sum_{\substack{l\le N^{1/2-\eta}\\(l,N)=1}}
 \left|\sum_{x\equiv N\bmod l}a(x)
        -\frac1{\ph(l)}\sum_{(x,l)=1}a(x)\right|
                 \ll_{\eta,H_0,\delta} N L^{-H_0}.
\end{equation}
Write $x=mq$, choose $D_1>H_0+4$ and partition the prime range
into $O(L^{D_1+1})$ intervals $(Q_0,Q_1]$ of ratio at most
$1+L^{-D_1}$, using a geometric progression and a final remainder.
Replace $mq\in I$ by $mQ_0\in I$ on each rectangle. Across all the
rectangles the changes occur only in two strips of total length
$O(NL^{-D_1})$ next to the endpoints of $I$. The total weight at
any changed integer is $O_\delta(1)$, since each $x\ll N$ has only
$O_\delta(1)$ prime divisors above $N^\delta$. Thus the cost in
\eqref{eq:conv} is at most a constant times
\[
 \sum_{l\le N^{1/2-\eta}}\left(\frac{NL^{-D_1}}{\ph(l)}+1\right)
 \ll NL^{1-D_1}+\sqrt N=o(NL^{-H_0}).
\]

On a rectangle the two sums in the discrepancy become
\[
 \sum_{mn\equiv N\bmod l}\alpha_m\beta_n
 \quad\text{and}\quad
 \frac1{\ph(l)}\sum_{(mn,l)=1}\alpha_m\beta_n ,
\]
where
\[
 \alpha_m=B^{-1}F(m)\I_{(m,N)=1}\I_{mQ_0\in I},\qquad
 \beta_n=\I_{Q_0<n\le Q_1}\I_{n\ {\rm prime}}\I_{(n,N)=1}.
\]
Take $M_1=N/Q_0$, $M_2=Q_1$. Their product is $\asymp N$, both
are at least $N^\delta$, and boundedness gives squared norms
$O_\delta(M_i)$. The prime number theorem in progressions in its
Siegel--Walfisz range \cite{IK}, subtracted at $Q_1$ and $Q_0$,
gives the small-modulus hypothesis of \eqref{eq:bilinear} for the
unrestricted prime interval. Indeed $\log Q_i\asymp_\delta L$,
and averaging the same estimate over reduced residues supplies
the coprime mean. Removing primes dividing $Ns$ costs $O(L)$ in
either sum, uniformly in $s\le N$, which is absorbed by
$M_2L^{-H}$ for every fixed $H$. Larger conductors have already
been treated by the large sieve in Section~\ref{sec:tools}.
Applying \eqref{eq:bilinear} with $A=H_0+D_1+3$ bounds the sum of
discrepancies for one rectangle by $O_{\eta,H_0,\delta}(NL^{-A})$.
Here $N^{1/2-\eta}\le\sqrt N/L^{B(A)}$ for large $N$.
Summing over rectangles proves \eqref{eq:conv}.

\medtitle{The sieve constant}
Fix $0<\eta<1/8$, let $R=N^{1/4-\eta}$ and put
\[
 G_R=\sum_{d\le R}h(d),\qquad z_e=\frac{\mu(e)h(e)}{G_R},\qquad
 \frac{\rho_d}{\ph(d)}
     =\sum_{\substack{d\mid e\\e\le R}}\mu(e/d)z_e .
\]
The indices of nonzero terms are odd and squarefree. We have
$\rho_1=1$ and $|\rho_d|\le\ph(d)h(d)\ll t$.
Also $G_R=\sigma_0^{-1}\log R+O(1)$. Indeed the Dirichlet series of
$h$ divided by $\zeta(1+s)$ has Euler factors
$(1-\ell^{-1-s})(1+\ell^{-s}/(\ell-2))$ at odd primes and
$1-2^{-1-s}$ at 2. This product converges absolutely for
$\Re s\ge-1/4$ and takes the value $\sigma_0^{-1}$ at zero.
Convolution with the harmonic sequence gives the assertion.

On $U$ the square of $\sum_{d\mid N-x}\rho_d$ is one. Expand
after extending the nonnegative sum to all $x$ with weight $a(x)$.
For $l=[d,e]\le R^2$, the residue sum vanishes if $(l,N)>1$ by
the support of $a$. Otherwise use \eqref{eq:conv}. With $\tau(l)$
the divisor function, at most $\tau(l)^2$ pairs have this least
common multiple. Cauchy's inequality, the pointwise discrepancy
bound $O_\delta(N/\ph(l))$ and
$\sum_{l\le R^2}\tau(l)^4/\ph(l)\ll L^{O(1)}$ give total error
$o(N/L)$. The divisor sum bound follows, for example, by extending
to the Euler product over primes up to $R^2$. Consequently
\begin{align*}
 \sum_{x\in U}a(x)&\le\sum_x a(x)W(Nx)+o(N/L),\\
 W(A)&=\sum_{\substack{d,e\le R\\(de,A)=1}}
                   \frac{\rho_d\rho_e}{\ph([d,e])}.
\end{align*}
For odd squarefree $d,e$, use
$\ph((d,e))=\sum_{l\mid(d,e)}1/h(l)$. In the first line below the index $l$
is restricted to odd squarefree integers. Inversion gives
\begin{align*}
 W(A)
 &=\sum_{\substack{l\le R\\(l,A)=1}}\frac1{h(l)}
     \left(\sum_{\substack{d\le R\\l\mid d,\ (d,A)=1}}
                       \rho_d/\ph(d)\right)^2\\
 &=\frac1{G_R^2}\sum_{\substack{l\le R\\(l,A)=1}}h(l)
     \left(\sum_{\substack{k\mid A\\kl\le R}}h(k)\right)^2
 \ \le\ \frac{H(A)}{G_R}.
\end{align*}
For the second equality the inner sum on the first line is
$\sum_{k\mid A,\,kl\le R}\mu(k)z_{kl}$. In the inequality bound just
one copy of the inner sum by $H(A)$. The other sums to $G_R$ after
splitting each odd squarefree integer into its common divisor with
$A$ and the coprime factor.

As $P\sim X/L$ and $G_R\sim(\log R)/\sigma_0$, we obtain
\[
  \ee a\le\big((1/4-\eta)^{-1}+o(1)\big)\nu_N(a)+o(1).
\]
All errors for fixed $\delta,\eta$ are uniform in the test and in
the sparse set. Since $\nu_N(F)\le1+o(1)$, we may first choose
$\eta$ small, then $\delta$ so that $B^{-1/2}+M/B$ is small,
and finally $N$ large. This gives \eqref{eq:dom}.
\end{proof}

\begin{corollary}\label{cor:tuple}
For a sparse set $\D$, fixed $k\ge1$, and arbitrary weights
$0\le f(q_1,\ldots,q_k)\le1$,
\begin{equation}\label{eq:tuple}
 \E\sum_{q_1,\ldots,q_k\in\D}^{\ne} f(q_1,\ldots,q_k)
                  \prod_i D_{q_i}
 \le 4\sum_{q_1,\ldots,q_k\in\D}^{\ne} f(q_1,\ldots,q_k)
                  \prod_i\pi_{q_i} +o(1).
\end{equation}
\end{corollary}
\begin{proof}
Restrict the left side to $J_{\D}\le K$ and divide the test by
$K^k$. It now takes values in $[0,1]$, so the change from $\E$ to
$\ee$ costs $O(t/L)$ by Lemma~\ref{lem:small}. Apply
Lemma~\ref{lem:dom}, multiply back by $K^k$, remove the restriction
on the reference side and use \eqref{eq:ref}. The discarded part
on $U$ is at most $\E J_{\D}^{k+1}/K$. Take $N\to\infty$ with
$K$ fixed, then $K\to\infty$, using \eqref{eq:Jmom}. All bounds are
uniform in the test at each fixed $k$.
\end{proof}

\section{An obstruction to sparse approximation}\label{sec:sparse}

\subsection{Idea of the argument}
A weight can be arbitrarily large. Reducing it modulo $2\pi$
gives a \emph{mark} in the compact circle $\T=\R/(2\pi\Z)$.
The target $1\bmod 2\pi$ still has infinite order. Pair a prime's
mark with its exponent $u_q=\log q/L$ so that the size of a product
is recorded by the sum of its exponents.

Suppose the sum of the marks on a typical row is close to $\alpha$.
Force divisibility by a product $d$ whose marked factors contribute
a prescribed sum close to $s$. Extra primes outside the marked
set bring $\theta=\log d/L$ close to $1/2$ from below. Staying
below $1/2$ lets us count these forced rows by \eqref{eq:bv}.
Approaching $1/2$ makes the exponent budget $1-\theta$ for the
remaining primes tend to the same value for every choice of $s$.

To identify the remaining factors we need divisibility information
about products reaching almost $N$. We pass to $\nu_N$ before
taking their moments. The comparison loses a factor of four, so
the remaining sum must be close to $\alpha-s$ with probability
at least $1/4$ in the limit. The central point is that the same
law works for \emph{every} attainable $s$. One probability law
can contain at most four such atoms.

For a measure $\lambda$ on $(0,1/2)\times\T$, let $\mathcal T(\lambda)$
consist of the sums
$\sum_i z_i$ over finite lists $(u_i,z_i)\in\supp\lambda$ with
$\sum_i u_i<1/2$. Repetitions are allowed, and the empty list
contributes zero. The set $\mathcal T(\lambda)$ is Borel. For each length,
restrict to $u_i\ge 1/m$ and $\sum_i u_i\le1/2-1/m$, take the
compact image under addition, and then take the union over $m$
and the lengths. We need a single law that gives a lower bound
for the probability of \emph{each} complementary sum.

\begin{lemma}[A common law for the remaining marks]\label{lem:remaining}
Let $\B$ be sparse, attach arbitrary $z_q\in\T$ to $q\in\B$, and
suppose that for some $\alpha\in\T$ along a sequence of even $N$,
\begin{equation}\label{eq:circle}
         V_N=\sum_{q\in\B} z_qD_q \xtoP\alpha\quad\text{in }\T.
\end{equation}
There exist two random finite configurations $\Xi$ and $\Psi$
on $(0,1/2)\times\T$ with the same finite first moment measure
$\lambda$ such that, with $\mathcal T=\mathcal T(\lambda)$,
\begin{align}
 &\sum_{(u,z)\in\Xi} z=\alpha
                     &&\text{almost surely}, \label{eq:Xi}\\
 &\sum_{(u,z)\in\Psi} u<1/2,\qquad
     Y:=\sum_{(u,z)\in\Psi} z\in \mathcal T
                     &&\text{almost surely}, \label{eq:reslaw}\\
 &\Pp(Y=\alpha-s)\ge1/4 &&(s\in \mathcal T).                       \label{eq:atom}
\end{align}
The first moment measure gives the expected number of points in
each measurable set. The two configurations may be defined on
different probability spaces.
\end{lemma}

Here is the dependence of the four steps in the proof.
\[
 \begin{array}{ccccc}
  &&\text{conditional process }\Xi\ (\mbox{\ref{lem:orig}})&&\\[-2pt]
  &\nearrow&&&\\[-4pt]
  \text{counting rule }(\mbox{\ref{lem:rule}})&&&&\\[-4pt]
  &\searrow&&&\\[-2pt]
  &&\text{forcing }(\mbox{\ref{lem:force}})&
  \longrightarrow&\text{common law }\Psi\ (\mbox{\ref{lem:law}})
 \end{array}
\]
Both branches use the same intensity measure. We fix the subsequence
and this measure before choosing any $s$.

\subsection{Removing small primes and constructing the first process}
By passing to a subsequence we may assume
\[
 \Lambda_N=\sum_{q\in\B}\pi_q\,\delta_{(u_q,z_q)}
        \weak\Lambda\quad\text{on }[0,1/2]\times\T.
\]
Let $\lambda$ be the restriction to $u>0$, regarded as a measure on
the same compact space. Its first marginal $\lambda_u$ is dominated
by $\dd u/u$ away from zero, by Mertens' theorem. In particular it
has no atoms, including at $1/2$. Choose $\beta_N\downarrow0$
sufficiently slowly, with $\beta_N L\to\infty$, so that for
\[
 \B_0=\{q\in\B:u_q\le\beta_N\},\qquad \B_+=\B\mathbin{\backslash}\B_0
\]
the restriction of $\Lambda_N$ to $\B_+$ converges weakly to
$\lambda$. This follows by diagonal selection along decreasing
positive continuity points. The largest individual mass on $\B_+$
tends to zero. Write
\[
 A_0=\{x:D_q(x)=0\text{ for every }q\in\B_0\},\qquad
 b_N=\prod_{q\in\B_0}(1-\pi_q).
\]
We may assume $b_N\to b>0$ since $\pi_q\le1/2$ and
$\sum_{\B_0}\pi_q\le M$.

\begin{phase}[Counting rule]\label{lem:rule}
Fix $m\ge0$, $\eta>0$ and $M'>0$. Let
$\mathcal D_N\subseteq\Q\mathbin{\backslash}\B_0$ contain $\B_+$
and satisfy $\sum_{q\in\mathcal D_N}\pi_q\le M'$. Take any family
$\mathcal R_N$ of ordered $m$-tuples of distinct primes from
$\mathcal D_N$ with $d(\mathbf q)=\prod_i q_i\le N^{1/2-\eta}$.
For either $\mathcal M_N=\ee$ or $\mathcal M_N=\nu_N$,
\[
 \sum_{\mathbf q\in\mathcal R_N}
 \left|\mathcal M_N\big(\I_{A_0}\I_{d(\mathbf q)\mid x}\big)
                     -b_N\pi_{d(\mathbf q)}\right|=o(1).
\]
The error is uniform in these families, also after inserting
coefficients of modulus at most one.
\end{phase}
\begin{proof}
Let $J_0=\sum_{q\in\B_0}D_q$. For each tuple compare
the two consecutive partial sums of inclusion-exclusion, of orders
$l-1$ and $l$, for $\I_{J_0=0}$. Their absolute difference is
$\binom{J_0}{l}$. In the independent model the corresponding gap,
summed with the original tuple weights, is at most
\[
    (M')^m\sum_{\substack{S\subseteq\B_0\\|S|=l}}
                  \prod_{q\in S}\pi_q
    \ \le\ (M')^m M^l/l! .
\]
For fixed $l$ every enlarged modulus is at most
$N^{1/2-\eta+l\beta_N}\le N^{1/2-\eta/2}$ eventually. It occurs
with multiplicity bounded in terms of $m,l$. For $\ee$ apply
\eqref{eq:bv}, and for $\nu_N$ apply \eqref{eq:ref}. For the
empty product use $\ee 1=1+O(t/L)$ and $\nu_N(1)=1+o(1)$. The sum
of absolute errors in each partial sum is $o(1)$ in both cases.
The actual and independent counts lie between their respective
Bonferroni bounds. Thus the upper limit of the discrepancy is at
most $(M')^mM^l/l!$. Let $l\to\infty$. The empty tuple in
particular gives $\mathcal M_N(\I_{A_0})\to b$.
\end{proof}

\begin{phase}[The original sample]\label{lem:orig}
Under the conditional law on $U$ given $A_0$, put
$\Xi_N=\sum_{q\in\B_+}D_q\,\delta_{(u_q,z_q)}$.
Along a further subsequence $\Xi_N\weak\Xi$ with first moment
measure $\lambda$, and \eqref{eq:Xi} holds.
\end{phase}
\begin{proof}
The first moment measure of $\Xi_N$ tends to $\lambda$. Away from
the upper endpoint this follows from Lemma~\ref{lem:rule}. The last band of width
$\eta$ has expected mass $O_b(\eta)+o(1)$ by Brun--Titchmarsh.
The expected number of points with $u$ close to zero is arbitrarily
small in the limit, by \eqref{eq:one} and $\lambda(\{0\}\times\T)=0$.
We use the space of finite configurations on $\mathcal X=[0,1/2]\times\T$,
with multiplicities. It is the disjoint union
$\coprod_{n\ge0}\mathcal X^n/\operatorname{Sym}(n)$ with the quotient topology
on each part. Each part is compact and metrizable. Thus a bound
on the expected count yields tightness. Sums of continuous
functions, the sum of circle marks and the sum of exponents are
continuous on this space. So are sums of continuous tests over
ordered tuples of distinct \emph{indices}, even when some marks
coincide. We use the standard point-process facts in \cite{Kal}.

By \eqref{eq:Jmom} and $\Pp(A_0)\to b>0$ the conditional counts
have bounded moments of every fixed order. Extract a weak limit
$\Xi$ of $\Xi_N$. Uniform integrability of the counts gives
$\E\Xi=\lambda$, so the limiting points lie in the support of
$\lambda$ and avoid both endpoint exponents almost surely. On
$A_0$ the sum of the marks of $\Xi_N$ is $V_N$.
By \eqref{eq:circle} this sum converges in conditional probability
to $\alpha$, proving \eqref{eq:Xi}.
\end{proof}

\subsection{Forcing a sum and transferring it to the reference measure}
\begin{phase}[Forced divisors]\label{lem:force}
For every $s\in \mathcal T(\lambda)$ there are choices of marked and
auxiliary primes at each sufficiently large stage $j$, with total
exponent $\theta$ satisfying
\begin{equation}\label{eq:theta}
       1/2-\xi_j\le\theta\le1/2-\eta_j,\qquad
       0<\eta_j<\xi_j,\qquad \xi_j\to0 .
\end{equation}
For fixed $j$, give each pair of a reference row $x\in A_0$ and
an allowed ordered tuple dividing $x$ weight proportional to
$\nu_N(\{x\})$. Call the resulting probability $\Pp_{j,N}$. If
$\Psi_{j,N}$ is the configuration of remaining marked primes in
$\B_+$, then
\begin{equation}\label{eq:forced}
 \liminf_{N\to\infty}\Pp_{j,N}
 \left(\dist\left(\sum_{(u,z)\in\Psi_{j,N}}z,\alpha-s\right)
                  \le2/j\right)\ge\tfrac14 .
\end{equation}
\end{phase}
\begin{proof}
Fix a representation of $s\in \mathcal T(\lambda)$. At stage $j$ take positive-mass
neighborhoods of its support points, bounded away from $u=0$ and
with null boundary, so that every corresponding sum of marks is
within $1/j$ of $s$. We also choose auxiliary primes outside $\B$.
To obtain \eqref{eq:theta}, observe that away from zero the
exponent measure of the primes of
$\Q\mathbin{\backslash}\B$ tends to $\dd u/u-\lambda_u$. This measure has
infinite mass on every interval $(0,h)$, since $\lambda$ is finite.
Choose support points $v_j\downarrow0$ of this difference measure.
For large $j$, choose an integer $k_j$ with
$1/2-\sum_i u_i-k_jv_j\in[v_j,2v_j)$. Require $k_j$ auxiliary
primes in a sufficiently small interval about $v_j$, then shrink
the original neighborhoods as needed. For instance, keep the
total variation in the chosen exponents below $v_j/2$ and use
$\eta_j=v_j/2$ and $\xi_j=5v_j/2$. Choose all interval boundaries
to have zero limiting mass. The number $k_j$ may tend to infinity.
At this point $j$ is fixed. Both the tuple length and the mass
bound $M'$ may depend on $j$, and all limits in $N$ below are
taken with these choices fixed.

Let $W_{j,N}$ count the ordered choices of distinct primes in the
specified positions that divide $x$. At fixed $j$ it is bounded by
a constant depending on the positions since every selected exponent is
bounded below. The sum of product weights $\prod_i\pi_{q_i}$ over
allowed choices tends to $w_j>0$, the product of the limiting
masses. Repetitions contribute $o(1)$ to this product calculation
because the largest individual mass tends to zero. The counting
rule applies with the extra primes from the auxiliary interval.
Writing $\mathcal G_{j,N}=\{\dist(V_N,\alpha)\le1/j\}$ and
$Z_{j,N}=\nu_N(\I_{A_0}W_{j,N})$, we have
\[
 \ee(\I_{A_0}W_{j,N})\longrightarrow bw_j,\qquad
 Z_{j,N}\longrightarrow bw_j>0.
\]
Set $F_{j,N}=\I_{A_0}W_{j,N}\I_{\mathcal G_{j,N}}$. The count $W_{j,N}$
is bounded by a fixed $C_j$ on all rows of either measure.
To obtain a test on \emph{every} pattern, replace $W_{j,N}$ by
$\min(W_{j,N},C_j)$ and divide by $C_j$. Its prime set has bounded
mass for fixed $j$. Using \eqref{eq:circle}, then
Lemma~\ref{lem:dom} with this test, and finally normalizing, gives
\[
 \begin{aligned}
   \ee F_{j,N}&=\ee(\I_{A_0}W_{j,N})+o(1)\to bw_j,\\
   \nu_N(F_{j,N})&\ge\tfrac14\,\ee F_{j,N}-o(1),\\
   \liminf_{N\to\infty}\Pp_{j,N}(\mathcal G_{j,N})
    &=\liminf_{N\to\infty}\frac{\nu_N(F_{j,N})}{Z_{j,N}}
      \ge\tfrac14 .
 \end{aligned}
\]
There is no division by a quantity tending to zero at this stage.
Remove the selected prime indices from the configuration, counting
a prime just once even if its square divides $x$. Their marked sum
lies within $1/j$ of $s$ and the auxiliary primes carry no mark.
Using the triangle inequality on $\mathcal G_{j,N}$ now gives \eqref{eq:forced}.
The remaining exponents sum to less than $1-\theta$, since the
full product of distinct primes divides $x<N$.
\end{proof}

\subsection{Why the remaining law is common to all forced sums}
\begin{phase}[Factorial moments and uniqueness]\label{lem:law}
The iterated weak limit of $\Psi_{j,N}$, first as $N\to\infty$
and then as $j\to\infty$, exists and has a law independent of the
choice of $s$ and of all auxiliary primes. Write $\Psi$ for a
configuration with this law. For each fixed $k\ge1$ its ordered
factorial moment on a bounded continuous test $f$ equals
\begin{equation}\label{eq:factor}
       \int f(y_1,\ldots,y_k)\,
             \I_{\sum_i u(y_i)<1/2}\prod_{i=1}^k\dd\lambda(y_i),
       \qquad y_i=(u(y_i),z(y_i)).
\end{equation}
\end{phase}
\begin{proof}
Write $\kappa_j$ for the limiting product law of the selected
positions, each position normalized by its own positive limiting
mass. Only the exponent is needed for auxiliary positions.
Let $\theta(\mathbf v)$ be the sum of their exponents and those
of the selected marked positions. We first show that at fixed $j$,
the limit in $N$ of the factorial moment, namely the mean sum of
$f$ over ordered $k$-tuples of distinct remaining indices, is
\[
 \int \left(\int_{\mathcal X^k} f(\mathbf y)
          \I_{\theta(\mathbf v)+\sum_i u(y_i)<1}
               \dd\lambda^{\otimes k}(\mathbf y)\right)
          \dd\kappa_j(\mathbf v).
\]

Append $k$ distinct marked primes, different from the selected
ones. Before normalization the average is a sum of divisibility
integrals against $\nu_N$, with $\I_{A_0}$ inserted. Truncate
inclusion-exclusion at orders $l-1,l$ as in Lemma~\ref{lem:rule},
working first with $f\ge0$ and then taking differences. For each of
these finitely many orders, \eqref{eq:ref} replaces the integral
by the product of the $\pi_q$'s times the indicator that the full
exponent sum is less than one. The total error is $o(1)$ for fixed
$j,k,l$. The extra small primes move this cutoff by at most
$l\beta_N$. In the product measure for the other positions the
cost of the resulting strip is $o(1)$. Indeed, in the strip at
least one of the finitely many exponents exceeds a fixed positive
constant. After the others are fixed, its available reciprocal
mass is $O_{j,k}(l\beta_N+1/L)$ by Mertens' theorem. Summing
over the possible positions proves the claim.

The small-prime factors can now be summed independently of the
cutoff. The upper limit of the Bonferroni gap is bounded by
$C_{j,k}\|f\|_\infty M^l/l!$, with $C_{j,k}$ independent of $l$.
Let $l\to\infty$ to obtain the factor $b$. The exclusions of
repeated prime indices among the other positions cost $o(1)$
in product mass, since the largest individual mass tends to zero.
The remaining product measures converge weakly. For every fixed
$\mathbf v$, the boundary $\sum_i u(y_i)=1-\theta(\mathbf v)$
has $\lambda^{\otimes k}$-measure zero by fixing $k-1$ variables
and using the absence of atoms in $\lambda_u$. The integral with
the cutoff therefore converges. Dividing by $Z_{j,N}\to bw_j$
gives the claimed formula at fixed $j$.

By \eqref{eq:theta} its difference from \eqref{eq:factor} is at most
\[
 \|f\|_\infty\,\lambda^{\otimes k}
     \left\{\tfrac12\le\sum_i u(y_i)\le\tfrac12+\xi_j\right\},
\]
which tends to zero by the same boundary argument. Thus the limit
is independent of the representation of $s$ and of the auxiliary
choices. No uniformity in $k_j$ or in $1/w_j$ is required.

\medtitle{Passage from moments to the common law}
At fixed $j$ the limiting factorial moment of order $k$ of the
count is at most $\lambda(\mathcal X)^k$, by taking $f=1$ above. Convergence
for $k=1$ yields tightness, and the bound at order $k+1$ gives
uniform integrability for order $k$. Hence every subsequential
limit has the stated factorial moments, by continuity on the
configuration space. For its count $H_*$ the binomial expansion
and monotone convergence give
\[
 \E\big[(1+a)^{H_*}\big]
 =\sum_{k\ge0}\frac{a^k}{k!}\E\big[(H_*)_k\big]
 \le \exp\big(a\lambda(\mathcal X)\big),\qquad a\ge0,
\]
where $(n)_k$ is the falling factorial. Thus the expansion of
$\E\prod_y(1+g(y))$ in factorial moments is absolutely convergent
for every bounded continuous $g$. Taking $1+g=e^{-h}$ for continuous
$h\ge0$ determines the Laplace functional, hence the law \cite{Kal}.
This proves convergence in $N$ to a law $\Psi_j$. The same moment
bounds hold uniformly for the $\Psi_j$, so the argument applies
again as $j\to\infty$. The resulting law $\Psi$ is determined by
\eqref{eq:factor} alone.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:remaining}]
Take $\Xi$ from Lemma~\ref{lem:orig} and $\Psi$ from
Lemma~\ref{lem:law}. The first moment measure of $\Psi$ is
$\lambda$ by \eqref{eq:factor} with
$k=1$. If a configuration of positive count $k$ had exponent sum
at least $1/2$, its $k!$ orderings would contribute to the $k$th
factorial measure on $\{\sum_i u(y_i)\ge1/2\}$, which has measure
zero by \eqref{eq:factor}. Taking the countable union over $k$
gives \eqref{eq:reslaw}. Finally, for a fixed closed ball about
$\alpha-s$ of positive radius, take $j$ large enough that the radius
exceeds $2/j$. Its inverse image under addition is closed.
Apply \eqref{eq:forced} to that closed set.
The closed-set inequality for weak convergence, first in $N$ and
then in $j$, gives probability at least $1/4$ for the mark sum of
$\Psi$ in this ball. Decreasing the radius to zero proves
\eqref{eq:atom}.
\end{proof}

\subsection{The finite set of sums}
\begin{proof}[Proof of Theorem~\ref{thm:sparse}]
Suppose \eqref{eq:forbid} holds. Take $\alpha=1\bmod 2\pi$ and
$z_q=a_q\bmod 2\pi$ in the circle. This puts the labels in a compact group
without imposing any bound on the coefficients. Then
\eqref{eq:circle} holds and $\alpha$ has infinite order. Apply
Lemma~\ref{lem:remaining}.

The atoms in \eqref{eq:atom} are distinct, so $|\mathcal T|\le4$.
By \eqref{eq:atom} and \eqref{eq:reslaw}, $\alpha-\mathcal T\subseteq \mathcal T$.
Reflection is an involution, so $\alpha-\mathcal T=\mathcal T$ and $0,\alpha\in \mathcal T$.
Almost surely every individual mark of $\Xi$ and $\Psi$ belongs to
$\mathcal T$, since the points lie in $\supp\lambda$ almost surely
and each has $0<u<1/2$.

Put $\mathcal H=\langle \mathcal T\rangle\subseteq\T$. The group is finitely
generated and abelian, so $\mathcal H/\operatorname{tors}(\mathcal H)
\simeq\Z^k$. The image of $\alpha$ is a nonzero vector $v$. Compose
the quotient map and this isomorphism with
$w\mapsto(v\cdot w)/(v\cdot v)$. This gives a homomorphism
$\ell:\mathcal H\to\R$ with $\ell(\alpha)=1$. Only the values on
the finite set $\mathcal T$ enter the expectations. Linearity, the common
first moment measure and \eqref{eq:Xi} give
\[
          \E\ell(Y)=\int\ell(z)\dd\lambda(u,z)
                    =\E\sum_{(u,z)\in\Xi}\ell(z)=1.
\]
If $|\mathcal T|=4$, the four atoms are equiprobable. Reflection
$z\mapsto\alpha-z$ gives expectation $1/2$. For $|\mathcal T|\le3$ the only
possible extra point besides $0,\alpha$ is fixed by reflection and
has image $1/2$. The atom at zero has mass at least $1/4$, so the
expectation is at most $3/4$. Both cases contradict the displayed
identity.
The common intensity forces the same expected sum in both processes,
whereas the atom bounds and reflection forbid it.
\end{proof}

\medtitle{The role of four}
This final argument would fail with an arbitrary comparison constant
$C>4$. To see the limitation of the \emph{finite-set argument alone},
work in $\R$ with $\alpha=1$, $c=1+2/(C-4)$ and
\[
 \mathcal T=\{1-c,0,1,c\},\qquad
 (p_{1-c},p_0,p_1,p_c)=(1/C,1/C,1/C,1-3/C).
\]
Reflection preserves the set, each atom has mass at least $1/C$,
and the mean is $c+(2-4c)/C=1$. These data do not assert the
existence of arithmetic configurations with this distribution.

\begin{proof}[Proof of Theorem~\ref{thm:prop}]
Otherwise there is a sequence $\eps_N\sqrt t\to0$, $\eps_N>0$, and
coefficients with $|K_a-1|\le\eps_N$ except on $o(P)$ rows, by
taking both candidate constants equal to $1/j$ successively.
By Lemma~\ref{lem:large} the corresponding independent trial hits
this interval with probability bounded below. By Lemma~\ref{lem:split}
the set $\B=\{q:|a_q|>2\eps_N\}$ is sparse and
$\sum_{q\notin\B}\pi_q a_q^2\ll\eps_N^2$. On $U$ the mean absolute
contribution from outside $\B$ is at most
\[
       \sum_{q\notin\B}|a_q|\E D_q
           \ll \eps_N\sqrt{B_N}=o(1)
\]
by Brun--Titchmarsh and Cauchy's inequality. The remaining sum
therefore satisfies \eqref{eq:forbid}, a contradiction.
\end{proof}

\subsection{A direct proof for the square loss}\label{sec:quad}
Here is a way to see the constant $1/t$ before treating general
losses. We will find a centered count $W$ of small prime factors
with $\E W^2\sim t$ and $\E[W(K_a-1)]=1+o(1)$ for every competitive
fit. The second identity means that the fit must retain a particular
fluctuation, regardless of the signs or sizes of the weights.
Cauchy's inequality will then give the lower bound.

Consider coefficients with $\E(1-K_a)^2\le2/t$. An upper bound
of the required size already follows by using only primes
$q\le N^{1/10}$ with the common coefficient
$(\sum_{q\le N^{1/10},\,q\in\Q}\pi_q)^{-1}$ and \eqref{eq:bv}.
Indeed, the prime mass up to $N^{1/10}$ is $\sim t$ and the
variance of the count is $\sim t$ by expanding the first two
moments. The change from $\ee$ to $\E$ costs $O(t^3/L)$ in
the second moment. This cutoff keeps products of two primes well
within \eqref{eq:bv}.
By Markov's inequality and Lemmas~\ref{lem:large} and
\ref{lem:split} with $A=10/\sqrt t$, the set
$\B=\{q:|a_q|>2A\}$ satisfies
\[
           \sum_{\B}\pi_q\ll1,\qquad
           \sum_{q\notin\B}a_q^2\pi_q\ll1/t.
\]
Write $K_a=F+H$ for the parts outside and inside $\B$, respectively,
and put $\mu_0=\sum_{q\notin\B}a_q\pi_q$. Then
$\E(F-\mu_0)^2\ll1/t$. Indeed below $N^{1/10}$ this follows by
expanding the second moment and applying \eqref{eq:bv}, while
above it each row contains at most ten primes and
Brun--Titchmarsh controls the second moment. The corresponding
deterministic mean above this cutoff is $O(t^{-1/2})$ by Cauchy's
inequality. Thus $\E|H-(1-\mu_0)|^2\ll1/t$. If
$\sqrt t\,|1-\mu_0|$ were unbounded, division of $H$ by
$1-\mu_0$ along a suitable subsequence would contradict
Theorem~\ref{thm:sparse}. We conclude
\begin{equation}\label{eq:quadsm}
             \mu_0=1+O(t^{-1/2}),\qquad \E H^2\ll1/t .
\end{equation}

\medtitle{Controlling the exceptional coefficients}
The individual coefficients in $H$ may be unbounded.
For $Z=\sqrt t\,H$ we use the replacement lemma in
Appendix~\ref{app:quad} (Lemma~\ref{lem:replace}). On a further
subsequence of any subsequence it gives
\begin{equation}\label{eq:Zprime}
 Z'=\sum_{q\in\B} b_q D_q,\quad
 \sum_{q\in\B} b_q^2/q\ll1,\quad
 \E(Z')^2\ll1,\quad \Pp(Z'\ne Z)=o(1).
\end{equation}
Equality on a set of probability tending to one suffices because
the test below has a fourth moment bound. The replacement lemma
uses the elementary arguments of Section~\ref{sec:patterns} and
the column estimates of Appendix~\ref{app:finite}. It is independent
of the comparison in Section~\ref{sec:dom}.

\medtitle{Testing against small prime factors}
Put $\omega=t^{-2}$, $R_0=N^\omega$,
$\mathcal A=\{q\in\Q\mathbin{\backslash}\B:q\le R_0\}$ and
$W=\sum_{q\in\mathcal A}(D_q-\pi_q)$. The discarded reciprocal
mass from $\Q$ is $O(1+\log t)$. Since $R_0^4\le N^{2/5}$ eventually,
expansion to order four and \eqref{eq:bv} give
\begin{equation}\label{eq:W}
        \E W=o(1),\qquad \E W^2=(1+o(1))t,\qquad \E W^4\ll t^2 .
\end{equation}
Consequently $\E[W^2\I_E]=o(t)$ whenever $\Pp(E)=o(1)$.

We give the mixed estimate needed for the large coefficients. For
any real $v_q$ with $\sum v_q^2/q\ll1$,
\begin{equation}\label{eq:mixed}
 \sum_{\substack{\ell\in\mathcal A,\ q\in\Q,\ q\ne\ell\\
                         q\le N^{1/2-2\omega}}}
         |v_q|\left|\E[(D_\ell-\pi_\ell)D_q]\right|=o(1).
\end{equation}
In fact for $d>1$ denote by $\Delta(d)$ the absolute discrepancy
in \eqref{eq:bv}, with the normalization $\ee$. The logarithmic
range of Lemma~\ref{lem:small} permits $d\le\sqrt N/L^{C'_A}$
for any saving $L^{-A}$. Our choice of $\omega$ leaves
$\ell q\le\sqrt N\exp(-L/t^2)$ in this range. The expectation
is bounded in modulus by
\[
               \frac P{|U|}
                   \big(\Delta(\ell q)+\pi_\ell\Delta(q)\big).
\]
For each of the two nonnegative terms $D_{\ell q}'$ inside the
parentheses, the unweighted sum is $\ll_A L^{-A}$ on taking a
slightly larger saving, and $D_{\ell q}'\ll1/(\ell q)$ by
Brun--Titchmarsh. Thus
\[
 \sum |v_q|D_{\ell q}'
   \le \Big(\sum v_q^2 D_{\ell q}'\Big)^{1/2}
          \Big(\sum D_{\ell q}'\Big)^{1/2}
   \ll \sqrt t\Big(\sum D_{\ell q}'\Big)^{1/2}=o(1).
\]
For the omitted upper band $q>N^{1/2-2\omega}$ the probability of
any hit is $O(\omega+1/L)$, by Brun--Titchmarsh and Mertens'
theorem. There are at most two hits per row. Its contribution to
$\sum v_qD_q$ has bounded second moment, and its pairing with $W$
is $o(\sqrt t)$ by \eqref{eq:W}.

By \eqref{eq:Zprime} and \eqref{eq:W},
$\E[WH]=t^{-1/2}\E[WZ']+o(1)=o(1)$. For the first equality use
Cauchy's inequality on the exceptional rows, with $Z,Z'$ bounded
in $L^2$. For the second use \eqref{eq:mixed}, the upper band
estimate and $\B\cap\mathcal A=\varnothing$. For $F$ take
$v_q=\sqrt t\,a_q$ off $\B$ and zero on $\B$. The same estimates
leave only the diagonal term
\[
       \E[WF]=\sum_{\ell\in\mathcal A}a_\ell\pi_\ell(1-\pi_\ell)
                  +o(1)=1+o(1).
\]
The diagonal errors are $o(1)$ by \eqref{eq:one}. For the last
equality use \eqref{eq:quadsm} and the two Cauchy bounds
\[
 \sum_{\substack{q\notin\B\\ q>R_0}}|a_q|\pi_q
   \ll\sqrt{\frac{1+\log t}{t}},\qquad
 \sum_{q\notin\B}|a_q|\pi_q^2\ll t^{-1/2}.
\]
Consequently $\E[W(1-F-H)]=-1+o(1)$, whence
\[
          \E(1-K_a)^2\ge
          \frac{|\E[W(1-F-H)]|^2}{\E W^2}
                         \ge\frac{1-o(1)}t.
\]
Every putative violating sequence admits the subsequence used in
\eqref{eq:Zprime}, proving the lower bound for the full sequence.
Together with the small-prime construction, this proves the
quadratic case directly.
For $r=2$, the parallelogram identity applied to a near minimizer
and the equal-weight fit on $\Q$ then gives
Theorem~\ref{thm:stable}. Indeed the latter has normalized loss
$1+o(1)$ by the same second-moment expansion below $N^{1/10}$.
The remaining terms in $Z_N$ are $O(t^{-1/2})$ pointwise since
their count and reciprocal mass are bounded. The midpoint is
admissible, so the squared $L^2$ distance of the two normalized
residuals is $o(1)$.

\section{The Gaussian component}\label{sec:gauss}

Our goal over the next two sections is to show that
$\E[R\mid G]=G+\E R$ for every integrable limit of the normalized
residuals. Recall the decomposition $R_N=Y_N+H_N$ from the
introduction. Here we treat the centered sum $Y_N$ with bounded
coefficients. Its limit has the form $mG+W_0$ with
$\E[W_0\mid G]=0$. The number $m$ will be fixed by the sparse
obstruction. The assertion concerns a conditional mean and imposes
no independence on $W_0$.

\begin{lemma}[Moment comparison]\label{lem:mom}
Fix $k\ge1$ and $\eta>0$. Consider a sum of monomials
$\prod_{i=1}^k(D_{q_i}-\pi_{q_i})$ over ordered $k$-tuples, allowing
repeated primes, with uniformly bounded coefficients. Suppose the
product of the \emph{distinct} primes in each tuple is at most
$N^{1/2-\eta}$. Replacing the indicators by independent $B_q$ of
means $\pi_q$ changes the expectation by $o(1)$.
\end{lemma}
\begin{proof}
For $J\subseteq\{1,\ldots,k\}$ put $d_J=\prod_{q\in\{q_i:i\in J\}}q$.
With $d_{\varnothing}=1$,
\[
 \prod_{i=1}^k(D_{q_i}-\pi_{q_i})
  =\sum_J(-1)^{k-|J|}\left(\prod_{i\notin J}\pi_{q_i}\right)
                         \I_{d_J\mid x}.
\]
For fixed $J$ and $d_J>1$, the indices in $J$ can be assigned to
the primes of $d_J$ in $O_k(1)$ ways. Summing the remaining factors
costs at most $(1+B_N)^k$. In the independent expansion the
indicator has mean $1/\ph(d_J)$. For $d_J=1$ the indicator is one
in both probability spaces. Thus \eqref{eq:bv} and the change of
normalization give total discrepancy
\[
 \ll_{k,\eta,A}(1+B_N)^k L^{-A}
        +(1+B_N)^k\,O_k(t/L)=o(1).
\]
For the second term we used that the sum of the independent
uncentered monomials with their factors of $\pi_q$ is
$O_k((1+B_N)^k)$, by grouping equal indices.
\end{proof}

\begin{lemma}[The Gaussian projection]\label{lem:joint}
Suppose that $|c_q|\le C$ and $\sum_q\pi_q c_q^2\le C$ for a
fixed $C$. Put
\[
        Y_N=\sum_q c_q(D_q-\pi_q),\qquad
        m_N=\frac1{\sqrt t}\sum_q c_q\pi_q .
\]
Then $Z_N\weak G$, and $Z_N,Y_N$ have bounded absolute moments of
each fixed positive order. For every fixed polynomial $f$,
\begin{equation}\label{eq:joint}
       \E[Y_N f(Z_N)]=m_N\,\E[G f(G)]+o(1).
\end{equation}
Consequently, if $m_N\to m$ and $(Z_N,Y_N)\weak(G,Y)$ along a
subsequence, then
\begin{equation}\label{eq:Ycond}
                      \E[Y\mid G]=mG.
\end{equation}
\end{lemma}

\begin{proof}
Fix an even integer $k\ge2$. First restrict all primes to
$q\le N^{1/(4k)}$. In the independent $k$th centered moment
singletons contribute zero. A block of size $j\ge2$ uses
$\E_{\Ind}|B_q-\pi_q|^j\le2\pi_q$. The square sum assumption
and the coefficient bound give $O_{C,k}(1)$ for the whole
moment. These estimates apply also to $c_q=1/\sqrt t$. The
comparison in Lemma~\ref{lem:mom} transfers them to $U$. The discarded primes
contribute $O_{C,k}(1)$ per row since at most $4k$ divide $x$ and
their reciprocal sum is bounded. For $Z_N$ the discarded
contribution is even $O_k(t^{-1/2})$. In its truncated independent
moments only pairings can contribute to the limit. Indeed, the variance
tends to one and each block of size at least three saves a factor
$t^{-1/2}$. Truncating separately for each degree proves convergence
of all moments of $Z_N$ to the Gaussian moments. The normal law
is determined by its moments, and the even moment bounds give the
claimed absolute moment bounds.

To prove \eqref{eq:joint}, remove $q>N^{1/2-\eta}$ from $Y_N$,
where $0<\eta<1/8$. The removed sum has second moment
$O_C(\eta)+o(1)$ by Brun--Titchmarsh, since at most two such primes
divide a row. Its contribution to $m_N$ is $o(1)$. Next restrict
$Z_N$ to $q\le N^\delta$ with
$0<\delta<\eta/(2+2\deg f)$, treating constant $f$ directly or
taking $\deg f=0$. This costs $o(1)$ by the moment bounds and the
pointwise $O_\delta(t^{-1/2})$ bound on the discarded sum.
The exponent of a product in this expansion is at most
$1/2-\eta+\delta\deg f\le1/2-\eta/2$. Lemma~\ref{lem:mom}
therefore applies term by term.

Let $T$ be the truncated independent version of $Z_N$. For a
retained prime $q$, write $T^{(q)}=T-(B_q-\pi_q)/\sqrt t$.
Terms from outside the truncation of $T$ have zero covariance.
Expanding the polynomial around $T^{(q)}$ yields
\[
 \E_{\Ind}[(B_q-\pi_q)f(T)]
    =\frac{\pi_q(1-\pi_q)}{\sqrt t}\,\E_{\Ind}f'(T^{(q)})
      +O_f(\pi_q/t).
\]
The derivative expectations tend uniformly to
$\E f'(G)=\E[Gf(G)]$, by the same moment bounds and Gaussian
integration by parts. Use $\sum_q\pi_q|c_q|=O_C(\sqrt t)$ and
$\sum_q\pi_q^2=O(1)$ when summing. The reciprocal mass above
$N^\delta$ is bounded for fixed $\delta$. Finally let
$\eta\downarrow0$. This proves \eqref{eq:joint}, with the error
from the first deletion controlled by Cauchy's inequality.

The moment bounds allow passage to the joint limit against each
polynomial. To see why these tests suffice, take
$h(G)=\E[Y\mid G]-mG\in L^2$. Its integral against every polynomial
is zero. For real $u$ the Taylor polynomials of $e^{iuG}$ converge
in $L^2$, by domination by $e^{|uG|}$. The Fourier transform of
the finite signed measure $h$ times the Gaussian law vanishes.
Fourier uniqueness gives $h=0$ almost surely, proving
\eqref{eq:Ycond}.
\end{proof}

\begin{corollary}\label{cor:small}
If $\B$ is sparse and $f_q$ are uniformly bounded, then any joint
limit $(G,V)$ of $(Z_N,\sum_{q\in\B} f_qD_q)$ satisfies
\begin{equation}\label{eq:smallcond}
                      \E[V\mid G]=\E V .
\end{equation}
\end{corollary}
\begin{proof}
Here $m_N=o(1)$ in Lemma~\ref{lem:joint}. The deterministic centering
differs from the actual mean by $o(1)$ by \eqref{eq:one}, and
\eqref{eq:Jmom} gives uniform integrability.
\end{proof}

\section{Unbounded coefficients and the conditional mean}\label{sec:clusters}

We isolate a probabilistic step. The indicators in the next lemma
are arbitrary, and the constant in the tuple bound need not be
sharp. The conclusion only concerns the integrable limit of the
sum. The individual coefficients may diverge and cancel.

For example, put $b_q=s_N$ on one class of primes and
$b_q=1-s_N$ on a second class, with $s_N\to\infty$. Let $C_1,C_2$
denote the two hit counts, assumed tight. With $d_N=1$ the sum is
\[
                 H_N=s_N(C_1-C_2)+C_2-1 .
\]
It is tight exactly when $\Pp(C_1=C_2)\to1$. Indeed the difference
is integral, so a nonzero difference has scaled magnitude at least
$s_N$, whereas $C_2-1$ is tight. Conversely, on equal counts the
large terms cancel. The next proof finds finitely many centers
playing the role of $s_N,1-s_N$, then uses the count patterns to
eliminate them.

\begin{lemma}[Unbounded marks]\label{lem:unbounded}
For each $N$ take a finite index set $\B$, indicators $D_q$ on
a probability space, and numbers $\pi_q\ge0$ with
$\sum_{\B}\pi_q\le M$. Assume
\begin{equation}\label{eq:markone}
          \sum_{q\in\B}|\E D_q-\pi_q|\to0 .
\end{equation}
Suppose that for one constant $C_0\ge1$, every fixed $k\ge1$
and all $f:\B^k\to[0,1]$,
\begin{equation}\label{eq:marktuple}
 \E\sum_{q_1,\ldots,q_k\in\B}^{\ne}f(q_1,\ldots,q_k)\prod_i D_{q_i}
 \le C_0\sum_{q_1,\ldots,q_k\in\B}^{\ne}
       f(q_1,\ldots,q_k)\prod_i\pi_{q_i}+o(1)
\end{equation}
uniformly in $f$. Let $Z_N$ be real random variables with
$Z_N\weak G$. Assume that every uniformly bounded real array
$f_q=f_{q,N}$ has the following property. For every subsequential joint weak limit
$(G,V)$ of $(Z_N,\sum_{q\in\B}f_qD_q)$ one has
$\E[V\mid G]=\E V$.

Let $b_q,d_N$ be arbitrary deterministic real numbers. If
\[
 H_N=\sum_{q\in\B} b_q D_q-d_N,\qquad
            (Z_N,H_N)\weak(G,H),\qquad \E|H|<\infty ,
\]
then $\E[H\mid G]=\E H$.
\end{lemma}

\begin{proof}
Write $J=\sum_{q\in\B}D_q$. Taking $f=1$ in
\eqref{eq:marktuple} bounds each fixed factorial moment and
hence each fixed moment of $J$. All extractions below preserve
the given law of $(G,H)$.

\medtitle{A finite number of moving centers}
Let $\lambda_N=\sum_{q\in\B}\pi_q\delta_{b_q}$ on $\R$.
We claim that there exists an integer $K$ independent of the
accuracy such that for each $\eps>0$, some fixed radius $D$
and at most $K$ intervals of that radius cover all but $\eps$ of
the mass of $\lambda_N$ for all sufficiently large $N$. The
intervals may move with $N$.

Define a measure of possible complementary sums by
\[
 \mu_N=\sum_{r\ge0}\frac1{r!}
       \int\delta_{d_N-y_1-\cdots-y_r}\prod_{i=1}^r\dd\lambda_N(y_i).
\]
Its mass is at most $e^M$, with the $r=0$ term equal to
$\delta_{d_N}$. Set
$E_N=\{y:\mu_N([y-D,y+D])<1/(2C_0)\}$.
Using the moment bounds for $J$, tightness of $H_N$ and Cauchy's inequality,
choose first $J_0$, then $D$, large enough that
\[
      \E\big[J\I_{\{J>J_0\}\cup\{|H_N|>D\}}\big]<\eps/4 .
\]
On any other row, a hit at $b_q\in E_N$ comes with $r=J-1$ other
marked indices with $|b_q+\sum_i b_{q_i}-d_N|\le D$.
For each $r<J_0$ write
\[
 F_r(q,q_1,\ldots,q_r)=\I_{b_q\in E_N}
                 \I_{|b_q+\sum_i b_{q_i}-d_N|\le D}.
\]
Every such hit gives $r!$ orderings of its actual companions.
Allowing additional choices can only increase the count. Thus by
\eqref{eq:markone} and \eqref{eq:marktuple},
\begin{align*}
 \lambda_N(E_N)
  &\le \frac\eps4+
       \sum_{r<J_0}\frac1{r!}
       \E\sum_{q,q_1,\ldots,q_r}^{\ne}
          F_r(q,q_1,\ldots,q_r)D_q\prod_iD_{q_i}+o(1)\\
  &\le \frac\eps4+
       C_0\sum_{r<J_0}\frac1{r!}
       \sum_{q,q_1,\ldots,q_r} F_r(q,q_1,\ldots,q_r)
                 \pi_q\prod_i\pi_{q_i}+o(1)\\
  &\le \frac\eps4+C_0\int_{E_N}\mu_N([y-D,y+D])\dd\lambda_N(y)+o(1)\\
  &\le \frac\eps4+\tfrac12\lambda_N(E_N)+o(1).
\end{align*}
We have dropped the distinctness restriction on the product side.
Hence $\lambda_N(E_N)<\eps$ eventually. Each remaining support
point $y$ gives an interval $[y-D,y+D]$ of $\mu_N$-mass at least
$1/(2C_0)$. Lemma~\ref{lem:hit} supplies at most
$K=\lceil 2C_0e^M\rceil$ points meeting all these intervals.
The radius-$D$ neighborhoods of those points form the required cover.

After extraction there are a fixed $k\le K$ and centers
$s_{1,N},\ldots,s_{k,N}$ with pairwise distances tending to infinity
such that
\begin{equation}\label{eq:tightcenters}
 \lim_{T\to\infty}\limsup_N
       \lambda_N\{y:\min_{1\le i\le k}|y-s_{i,N}|>T\}=0 .
\end{equation}
To justify the extraction, call a family of centers on a subsequence
admissible if their pairwise distances tend to infinity and each
has at least $\delta>0$ mass in a fixed radius $R$, uniformly along
that subsequence. The numbers $\delta,R$ may depend on the family.
A cover with error $<\delta$ must eventually meet each of these
neighborhoods, and no one covering interval can meet two. Thus
an admissible family has at most $K$ members.

Choose a family of largest possible cardinality over all
subsequences, including the empty family. If its size is positive
and \eqref{eq:tightcenters} fails, there are $\eps_0>0$ and a
further sequence $N_j$ with mass at least $\eps_0$ beyond distance
$T_j$ from every selected center, where $T_j\uparrow\infty$.
Indeed one can take $T_j=j$ and pick $N_j>N_{j-1}$ successively
using the positive limiting upper bound. A cover with error
$\eps_0/2$ has an interval of fixed radius $D$ containing at least
$\eps_0/(2K)$ of this distant mass. Its center is at distance
$\ge T_j-D$ from the old centers, contradicting maximality.
If the maximal size is zero the same cover argument implies
$\lambda_N(\R)\to0$, and a dummy center at zero suffices.

Assign each $q\in\B$ to a nearest center, breaking ties by index,
and put
\[
 i_q=i(q),\quad r_q=b_q-s_{i_q,N},\quad
 \Xi_N=\sum_{q\in\B}D_q\,\delta_{(i_q,r_q)},\quad
 \rho_N=\sum_{q\in\B}\pi_q\,\delta_{(i_q,r_q)}.
\]
These configurations are on $\{1,\ldots,k\}\times\R$. In this
section we use $\Xi_N$ only for these centered marks. Their counts
are tight by the first moment bound. Equations \eqref{eq:tightcenters}
and \eqref{eq:markone} control the probability that any mark escapes
a large compact set. The space of finite configurations with
multiplicities on $\{1,\ldots,k\}\times\R$ is Polish. Indeed it is
the countable topological sum of the fixed-count spaces, each
a quotient of a Polish product by a finite permutation group.
A bound on the count and a compact set containing all marks give
a compact family of configurations. Prokhorov's theorem \cite{Kal}
therefore gives a subsequence on which
\[
       \rho_N\weak\rho,\qquad
       (Z_N,H_N,\Xi_N)\weak(G,H,\Xi).
\]
Write $\Xi^{[2]}$ for the counting measure of ordered pairs of
distinct indices, allowing equal marks. By \eqref{eq:markone},
\eqref{eq:marktuple} with $k=2$ there, and uniform integrability of the
squared counts from the third moment bound,
\begin{equation}\label{eq:second}
                  \E\Xi=\rho,\qquad
                  \E\Xi^{[2]}\le C_0\rho\otimes\rho .
\end{equation}
For the second assertion test with bounded continuous nonnegative
functions and allow repeated indices on the product side. These
test inequalities give the stated measure inequality.

\medtitle{Eliminating the centers}
Let $C_N$ and $C$ count the points of each type $i$ in $\Xi_N$ and
$\Xi$, respectively. Write $S=\int r\dd\Xi(i,r)$. On the spaces
of finite configurations with a fixed count, both the count vector
and the sum of the real coordinates are continuous. Hence
\[
       s_N\cdot C_N-d_N
       =H_N-\int r\dd\Xi_N(i,r)\ \weak\ H-S
\]
jointly with the variables above. Applying Lemma~\ref{lem:affine}
to the integer vectors $C_N$, we obtain a fixed $\gamma\in\R^k$
and $d\in\R$ with
\begin{equation}\label{eq:linear}
                      H=S+\gamma\cdot C-d
                             \quad\text{almost surely}.
\end{equation}
No bounds on the original centers have been assumed.

\medtitle{Integrability of individual marks}
Since $H$ and the counts are integrable, \eqref{eq:linear} gives
$\E|S|<\infty$. We need the stronger conclusion
\begin{equation}\label{eq:int}
                        \int |r|\dd\rho(i,r)<\infty .
\end{equation}
Write $E_k=\{1,\ldots,k\}\times\R$, with $r(p)$ the second
coordinate of a point $p$. For $B\ge1$ and $T>0$, call a position
bad if there are more than $B$ other positions or if one companion
$p'$ has $|r(p')|>T/B$. For every nonnegative Borel function
$\varphi$ on $E_k$, \eqref{eq:second} gives
\begin{align*}
 \E\sum_{p\ {\rm bad}}\varphi(p)
 &\le \E\int\varphi(p)
       \big(B^{-1}+\I_{|r(p')|>T/B}\big)
                     \dd\Xi^{[2]}(p,p')\\
 &\le C_0\big(B^{-1}\rho(E_k)+\rho\{|r|>T/B\}\big)
                                \int\varphi\,\dd\rho .
\end{align*}
The first bound counts companions, including those with the same
mark but a different position. For unbounded tests apply the bounds
first to $\varphi\wedge n$ and then use monotone convergence.
Since $\rho$ is finite, choose $B$ large and then $T$ large so that
the multiplier in the second line is at most $1/2$. Applied to
indicators, this says that the expected counting measure of good
positions dominates $\rho/2$.

There is at most one good position with $|r(p)|>2T$. Its companions
have total absolute size at most $T$, so $|r(p)|\le2|S|$.
Integrating the nonnegative test $|r|\I_{|r|>2T}$ against the
good-position measure now gives
\[
 \tfrac12\int_{|r|>2T}|r|\,\dd\rho
 \le \E\sum_{p\ {\rm good}} |r(p)|\I_{|r(p)|>2T}
 \le 2\E|S|.
\]
Together with $\rho(E_k)<\infty$ this proves \eqref{eq:int}.

For $A>0$ truncate $r_q$ to $f_q=\max(-A,\min(r_q,A))$. Apply
the bounded-array hypothesis to this array and to each type
indicator. These are continuous
tests of the centered marks, so the sums converge jointly with
$Z_N$ along the chosen subsequence. In the limit the truncated
sum $S_A$ satisfies
\[
 \E|S_A-S|\le\int (|r|-A)_+\,\dd\rho\longrightarrow0
\]
by \eqref{eq:second} and \eqref{eq:int}. Thus
$\E[C\mid G]=\E C$ componentwise, and the $L^1$ contraction of
conditional expectation gives $\E[S\mid G]=\E S$.
Equation \eqref{eq:linear} proves $\E[H\mid G]=\E H$.
\end{proof}

\begin{proposition}[Conditional mean]\label{prop:cond}
Let $a=a(N)$ be any sequence of coefficient vectors for which
$R_N=\sqrt t(K_a-1)$ is tight. Every subsequential joint limit
$(G,R)$ of $(Z_N,R_N)$ with $\E|R|<\infty$ satisfies
\begin{equation}\label{eq:cond}
                      \E[R\mid G]=G+\E R .
\end{equation}
\end{proposition}

\begin{proof}
Work along a subsequence realizing such a limit. We shall take
further subsequences without altering the law of $(G,R)$.

\medtitle{Separating the sparse part}
Put $b_q=\sqrt t\,a_q$. Take a fixed $A>0$ so that
$\Pp(|R_N|\le A)\ge9/10$ for all sufficiently large $N$.
By \eqref{eq:large} this event intersects the large-factor event
in a positive proportion of the rows. Equations \eqref{eq:transfer}
and \eqref{eq:split} with center $\sqrt t$ give
\[
 \B=\{q:|b_q|>2A\},\qquad
 \sum_{q\in\B}\pi_q\le M,\qquad
 \sum_{q\notin\B}\pi_q b_q^2=O(1)
\]
for a fixed $M$. Use Lemma~\ref{lem:joint} with
$c_q=b_q\I_{q\notin\B}$ and split
\begin{equation}\label{eq:decomp}
 d_N=\sqrt t-\sum_q c_q\pi_q,\qquad
 H_N=\sum_{q\in\B} b_qD_q-d_N,\qquad R_N=Y_N+H_N .
\end{equation}
The moment bounds imply that $H_N$ is tight. In fact $d_N=O(1)$.
If $|d_N|\to\infty$ along a further subsequence, the coefficients
$b_q/d_N$ on $\B$ would give \eqref{eq:forbid}, contrary to
Theorem~\ref{thm:sparse}. Hence $m_N=1-d_N/\sqrt t\to1$
in Lemma~\ref{lem:joint}.

Pass to a further joint limit
$(Z_N,Y_N,H_N)\weak(G,Y,H)$, so that $R=Y+H$.
The variable $Y$ is square integrable by Lemma~\ref{lem:joint},
and hence $H$ is integrable. Apply Lemma~\ref{lem:unbounded}
to the sparse part. Hypotheses \eqref{eq:markone} and
\eqref{eq:marktuple} hold by \eqref{eq:one} and
Corollary~\ref{cor:tuple} with $C_0=4$. The bounded-array
hypothesis is Corollary~\ref{cor:small}. Thus
$\E[H\mid G]=\E H$. Since $m_N\to1$, equation \eqref{eq:Ycond}
gives $\E[Y\mid G]=G$. Adding proves \eqref{eq:cond}.
\end{proof}

\section{Sharp loss, stability and duality}\label{sec:finish}

Only a translation and conditionally centered noise remain in the
limit. In $R=G+c+\varepsilon_0$ the shift is
$c=\E R$ and the noise satisfies $\E[\varepsilon_0\mid G]=0$.
Conditional Jensen removes this noise from the lower bound, leaving
a one-dimensional minimization. The main dependencies are
\[
\begin{array}{rcl}
 \text{Lemmas }\mbox{\ref{lem:large}},\mbox{\ref{lem:split}}
       +\text{ Theorem }\mbox{\ref{thm:sparse}}
     &\longrightarrow& d_N=O(1),\ m_N\to1\\
 \text{Lemma }\mbox{\ref{lem:joint}}
     &\longrightarrow& \E[Y\mid G]=G\\
 \text{Corollaries }\mbox{\ref{cor:tuple}},\mbox{\ref{cor:small}}
       +\text{ Lemma }\mbox{\ref{lem:unbounded}}
     &\longrightarrow& \E[H\mid G]=\E H\\
 \text{Proposition }\mbox{\ref{prop:cond}}+\text{ Jensen}
     &\longrightarrow& \text{Theorems }\mbox{\ref{thm:main}},\mbox{\ref{thm:general}}\\
 \text{Theorem }\mbox{\ref{thm:main}}+\text{ midpoint or duality}
     &\longrightarrow& \text{Theorems }\mbox{\ref{thm:stable}},\mbox{\ref{thm:dual}}.
\end{array}
\]
We give the power-loss argument first to retain the explicit
finite-sample modulus \eqref{eq:modulus}. Section~\ref{sec:convex}
recovers the asymptotic conclusions in a more general setting.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Since $\ee=(|U|/P)\E$ and $|U|/P\to1$, the leading term is
unchanged if we work with $\E$. Choose equal coefficients
$a_q=1/B_N$. The normalized residual then equals
\begin{equation}\label{eq:equal}
                  S_N=\frac{t}{B_N}Z_N.
\end{equation}
By Lemma~\ref{lem:joint}, \eqref{eq:one}, and uniform integrability
of $|Z_N|^r$ from a higher moment bound, $\E|S_N|^r\to m_r$.

For the reverse inequality take an arbitrary sequence of coefficients
and a subsequence along which $\E|R_N|^r$ tends to its lower limit.
If this limit is finite, $R_N$ is tight. Take a further subsequence
with $(Z_N,R_N)\weak(G,R)$. Lower semicontinuity gives
$\E|R|^r\le\liminf\E|R_N|^r$. Thus Proposition~\ref{prop:cond},
conditional Jensen and symmetry of $G$ yield
\[
 \liminf\E|R_N|^r
       \ \ge\ \E|R|^r
       \ \ge\ \E|G+\E R|^r
       \ \ge\ \E|G|^r .
\]
The last inequality follows by convexity and evenness in the
translation parameter. This works also at $r=1$, without requiring
uniform integrability of the original sequence of residuals.
Applying the bound to arbitrarily close minimizers finishes the
proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:stable}]
Let $R_N$ be any asymptotically optimal normalized residual and
$S_N$ the one in \eqref{eq:equal}. There is a finite-sample
estimate. Put
\[
 d_{r,N}=\inf_a\norm{\sqrt t(K_a-1)}_r,\qquad
 s=\max\{r,r/(r-1)\}.
\]
The midpoint of two feasible residuals is feasible. Thus
Clarkson's inequalities \cite{Clarkson} give
\begin{equation}\label{eq:modulus}
 d_{r,N}^{\,s}+\left(\tfrac12\norm{R_N-S_N}_r\right)^s
 \le\left(\frac{\norm{R_N}_r^r+\norm{S_N}_r^r}{2}\right)^{s/r}.
\end{equation}
Indeed, the inequalities hold with the norm of the midpoint
in place of $d_{r,N}$, with $s=r$ for $r\ge2$ and $s=r/(r-1)$
for $1<r\le2$. In the second case, dividing the inequality for
the sum and difference by $2^s$ gives the factor
$2^{1-s}=2^{-s/r}$ on the right. For $r=2$ the midpoint form is
the parallelogram identity. By Theorem~\ref{thm:main}, $d_{r,N}$
and both norms
on the right tend to $m_r^{1/r}$. Consequently
$\norm{R_N-S_N}_r\to0$. Finally,
$\norm{S_N-Z_N}_r=o(1)$ by \eqref{eq:equal} and Lemma~\ref{lem:joint}.
\end{proof}

\medtitle{A scalar proof of qualitative stability}
Clarkson's inequalities apply separately on each $L^r(U)$, in
every dimension. The following scalar argument isolates the
pointwise strict-convexity step and the averaging step. This is
the version formalized in the accompanying Lean files
\emph{Scalar.lean} and \emph{Stability.lean}. Fix $r>1$
and put
\[
 J_r(x,y)=|x|^r+|y|^r-2\left|\frac{x+y}{2}\right|^r .
\]
For every $\eps>0$ there is $C_{r,\eps}<\infty$ such that
\[
 |x-y|^r\le\eps\big(|x|^r+|y|^r\big)+C_{r,\eps}J_r(x,y)
                    \qquad (x,y\in\R).
\]
For $x\ne y$, divide by $|x-y|^r$ and set $z=x/(x-y)$.
It suffices to prove the inequality for $(z,z-1)$. Put
$R=\max(1,1/\eps)$. For $|z|\ge R$ the first term on the right
is at least one. On $[-R,R]$ the continuous function $J_r(z,z-1)$
has a positive minimum by strict convexity. Take $C_{r,\eps}$
to be its reciprocal. The inequality also holds for $x=y$.

Apply the inequality to $R_N,S_N$ and average. Midpoint feasibility gives
\[
 0\le \E J_r(R_N,S_N)
 \le \E|R_N|^r+\E|S_N|^r-2d_{r,N}^r\longrightarrow0 .
\]
Hence $\limsup_N\E|R_N-S_N|^r\le 2\eps m_r$. Letting $\eps$
tend to zero gives the same stability conclusion.

\begin{proof}[Proof of Theorem~\ref{thm:dual}]
The distance of the all-ones vector $\mathbf 1$ to the range of $A$
in the unnormalized $\ell^1$ norm equals
\[
  \min_a\|\mathbf 1-Aa\|_{\ell^1}
     =\max_{\substack{\|w\|_\infty\le1\\ A^{\mathsf T}w=0}}
                         \langle w,\mathbf 1\rangle .
\]
For example, a norming functional in the quotient by the range
lifts to such a $w$, and the reverse bound follows immediately
from the constraints. Apply \eqref{eq:main} with $r=1$.
Among maximizers choose one with the fewest coordinates in
$(-1,1)$. If their number exceeded $\rank A$, there would be a
nonzero $v$ supported on them with $A^{\mathsf T}v=0$. Both
$w+\eps v$ and $w-\eps v$ are feasible for small $\eps>0$,
so optimality implies $\sum_x v_x=0$. Move along this direction
until a coordinate first reaches the boundary. This preserves the
objective and decreases the number of interior coordinates, a
contradiction. Thus at most $\rank A=O(\sqrt N/L)$ coordinates
need be fractional.

For every feasible $w$, summing the column constraints gives
\[
                \sqrt t\,\E w=-\frac{t}{B_N}\E[w Z_N].
\]
If the left side tends to $\E|G|$, then
$\E[|Z_N|+w Z_N]\to0$. On $|Z_N|\ge\delta$ the integrand bounds
$\delta |w+\sgn Z_N|$ from below. On the complementary event the
absolute difference is at most two. Let $N\to\infty$ and then
$\delta\downarrow0$ using $\Pp(G=0)=0$. This proves the last claim.
\end{proof}

\section{Convex losses and asymmetric balance}\label{sec:convex}

The conditional mean identity also permits a change of loss. Here
the loss is applied to the \emph{normalized} residual
$R_N=\sqrt t(K_a-1)$. A translation of its limiting law can be
produced by a small change in the common coefficient.
For the chosen loss $V$, we call a sequence $a(N)$ asymptotically
optimal if
\[
 \E V\big(\sqrt t(K_{a(N)}-1)\big)
       -\inf_{b\in\R^{\Q}}\E V\big(\sqrt t(K_b-1)\big)\to0 .
\]

\begin{theorem}\label{thm:general}
Let $V:\R\to[0,\infty)$ be finite and convex. Suppose
$V(y)\to\infty$ as $|y|\to\infty$ and
$V(y)\ll1+|y|^k$ for some fixed $k$. Then
\begin{equation}\label{eq:convex}
      \lim_{N\to\infty}\inf_a \E V(R_N)
             = \min_{c\in\R}\E V(G+c).
\end{equation}
The minimum on the right has a unique minimizer $c_V$. For every
asymptotically optimal sequence, the variables $R_N$ and $V(R_N)$
are uniformly integrable. Each joint limit $(G,R)$ satisfies
\begin{equation}\label{eq:Vcond}
       \E[R\mid G]=G+c_V,\qquad
       \E[V(R)\mid G]=V(G+c_V).
\end{equation}
If $V$ is strictly convex, then
$\norm{R_N-Z_N-c_V}_1\to0$.
\end{theorem}

\begin{proof}
By convexity and growth at both ends there are constants
$b>0$ and $B<\infty$ with $V(y)\ge b|y|-B$. Thus the Gaussian
average is finite, continuous and tends to infinity at both ends.
It is strictly convex in the translation. Indeed, equality in a
midpoint inequality for two distinct translations would imply that
$V$ is affine on almost every translate of an interval of positive
length. The Gaussian density is positive everywhere, so continuity
gives equality for every translate. The overlapping intervals would
make $V$ affine on the whole line, which is impossible.

Choose $a_q=(1+c/\sqrt t)/B_N$. By \eqref{eq:equal},
\[
           R_N=c+(1+c/\sqrt t)S_N .
\]
Lemma~\ref{lem:joint} and the polynomial bound give convergence
of the expected loss to $\E V(G+c)$. Conversely, bounded expected
loss makes $R_N$ tight. Each joint limit has integrable $R$, so
Proposition~\ref{prop:cond} and Jensen's inequality give, along
the corresponding subsequence,
\[
  \liminf \E V(R_N)\ge \E V(R)\ge \E V(G+\E R)
                               \ge \E V(G+c_V).
\]
Taking a subsequence realizing the lower limit gives
\eqref{eq:convex}.

For near minimizers equality holds throughout. Uniqueness gives
$\E R=c_V$, and the nonnegative gap in conditional Jensen has
expectation zero. This proves \eqref{eq:Vcond}. To see the
uniform integrability explicitly, write $W_N=V(R_N)$ and $W=V(R)$.
On the chosen subsequence, for fixed $A>0$,
\[
 \lim_N \E(W_N-A)_+
   =\lim_N\big(\E W_N-\E(W_N\wedge A)\big)=\E(W-A)_+ .
\]
The last quantity tends to zero as $A\to\infty$. Since
$W_N\I_{W_N>2A}\le2(W_N-A)_+$, this gives uniform integrability
along that subsequence, also for $R_N$ by the linear lower bound.
A violating subsequence would itself have a further convergent
subsequence of this kind, so both conclusions hold for the full
sequence.

If $V$ is strictly convex, apply the equality case of Jensen's
inequality to the conditional law of $R$ given $G$. For almost
every value of $G$, a supporting line at the conditional mean
lies strictly below $V$ at every other point. Equality in
\eqref{eq:Vcond} therefore makes this law a point mass at $G+c_V$.
It follows that $R_N-Z_N-c_V$ tends to zero in distribution,
hence in probability. Uniform integrability and the moment bounds
for $Z_N$ give the asserted $L^1$ convergence.
\end{proof}

\medtitle{Recovering power losses}
For $V(y)=|y|^r$, $r\ge1$, symmetry gives $c_V=0$, so
\eqref{eq:convex} and $|U|\sim P$ recover Theorem~\ref{thm:main}.
When $r>1$, strict convexity gives $R_N-Z_N\to0$ in probability.
The uniform integrability of $|R_N|^r$ just proved and that of
$|Z_N|^r$ from Lemma~\ref{lem:joint} imply uniform integrability
of $|R_N-Z_N|^r$. This extra step recovers the full conclusion of
Theorem~\ref{thm:stable}.

\medtitle{What absolute loss determines}
For $V(y)=|y|$ the two identities in \eqref{eq:Vcond} determine
the conditional first and first absolute moments in every limit.
For every bounded continuous $f$, a near minimizer satisfies
\begin{align*}
    \E[f(Z_N)R_N]&\longrightarrow \E[f(G)G],\\
    \E[f(Z_N)|R_N|]&\longrightarrow \E[f(G)|G|].
\end{align*}
Indeed $c_V=0$ by symmetry and uniform integrability permits passage
to each joint limit. In particular
$\E\big[|R_N|-R_N\sgn Z_N\big]\to0$, since $G$ has no atom at zero.
This controls sign errors weighted by $|R_N|$. To see the limitation,
take a fair sign $\xi$ independent of $G$ and set $R=G(1+\xi)$.
Then $\E[R\mid G]=G$ and $\E[|R|\mid G]=|G|$, yet
$\E|R-G|=\E|G|>0$. This is a counterexample to inferring $L^1$
stability from the two limit identities alone. Whether such a law
can arise from the arithmetic fits is a separate question.

\subsection{Asymmetric balance}
\begin{corollary}[Asymmetric balance]\label{cor:quantile}
Let $\Phi$ and $\phi$ be the standard normal distribution function
and density. Fix $0<\tau<1$ and put $z_\tau=\Phi^{-1}(\tau)$.
Then
\begin{equation}\label{eq:asym}
 \max_{\substack{-\tau\le w_x\le1-\tau\\ A^{\mathsf T}w=0}}
        \sum_{x\in U}w_x
       = \big(\phi(z_\tau)+o(1)\big)\frac{P}{\sqrt t}.
\end{equation}
Every feasible sequence attaining the leading term satisfies
\[
       \E\big|w_x-(\I_{Z_N(x)<z_\tau}-\tau)\big|\longrightarrow0 .
\]
As in Theorem~\ref{thm:dual}, a maximizer can be chosen with at
most $\rank A$ coordinates strictly inside the interval.
\end{corollary}

The corresponding asymptotically optimal fit is
$(1-z_\tau/\sqrt t)\omega_{\Q}/B_N$. Its normalized error tends
in law to $G-z_\tau$, so the proportion of fitted values below
the target tends to $\tau$. The dual profile is the indicator of
this lower tail centered by its limiting probability. The profile
itself need not satisfy the exact finite constraints.

\begin{proof}
Use the quantile loss \cite{KB} with our sign convention,
\[
     V_\tau(y)=\tau\max(y,0)+(1-\tau)\max(-y,0).
\]
The derivative of $\E V_\tau(G+c)$ is $\tau-\Phi(-c)$.
Hence the minimum occurs at $c=-z_\tau$. Writing $z=z_\tau$ and
using $\phi'(u)=-u\phi(u)$, we obtain
\begin{align*}
 \E V_\tau(G-z)
 &=\tau\{\phi(z)-z(1-\Phi(z))\}\\
 &\quad +(1-\tau)\{\phi(z)+z\Phi(z)\}=\phi(z).
\end{align*}
Since $V_\tau(y)=\max_{-\tau\le w\le1-\tau}(-wy)$,
finite linear programming duality gives
\[
 \min_a\sum_{x\in U}V_\tau(K_a(x)-1)
       =\max_{\substack{-\tau\le w_x\le1-\tau\\A^{\mathsf T}w=0}}
                                      \sum_{x\in U} w_x .
\]
Indeed, introduce $u,v\ge0$ with $u-v=Aa-\mathbf1$ and minimize
the sum of $\tau u_x+(1-\tau)v_x$. Add the multiplier term
$\langle w,\mathbf1+u-v-Aa\rangle$. The coefficients of
$u_x,v_x$ become $\tau+w_x$ and $1-\tau-w_x$, and the free
variables $a$ impose $A^{\mathsf T}w=0$. The primal is feasible
and bounded below. Positive homogeneity, $|U|\sim P$ and
Theorem~\ref{thm:general} prove \eqref{eq:asym}.

Take the common coefficient with $c=-z_\tau$ from the proof
of Theorem~\ref{thm:general} and denote its residual by $T_N$
on the normalized scale. Feasibility gives
$\E[wT_N]=-\sqrt t\,\E w$. For a near maximizer,
\[
       \E\big[V_\tau(T_N)+wT_N\big]
       =\E\big[|T_N|\,|w-(\I_{T_N<0}-\tau)|\big]\longrightarrow0 .
\]
For every $\delta>0$, the mean absolute difference from
$\I_{T_N<0}-\tau$ is bounded by the last weighted expectation
divided by $\delta$, plus $\Pp(|T_N|\le\delta)$. Also the two
threshold indicators can differ only if
\[
 |Z_N-z_\tau|\le\delta\qquad\text{or}\qquad
 |T_N-(Z_N-z_\tau)|>\delta .
\]
The second probability tends to zero by \eqref{eq:equal} and the
choice of the common coefficient. Since $Z_N\weak G$ and
$\Pp(G=z_\tau)=0$, taking $N\to\infty$ and then $\delta\downarrow0$
proves the assertion. The perturbation argument in
Theorem~\ref{thm:dual} applies to this box as well. At
$\tau=1/2$, doubling the weights recovers \eqref{eq:dual}.
\end{proof}

\section{Further directions}\label{sec:directions}

\subsection{Changing the range and the normalization}
Keep $U$ fixed and allow primes $q\le y$ with $q\nmid N$.
For any fixed $0<\theta\le1/2$ and $y=N^\theta$,
\[
 \inf_a\E|1-K_a|^r=(m_r+o(1))t^{-r/2}\qquad(1\le r<\infty).
\]
The lower bound follows by inclusion of the smaller space in the
one at $\sqrt N$. The discarded primes have bounded reciprocal
mass and at most $1/\theta$ hits per row, so equal weights on the
smaller set, normalized by its own mass, have the same Gaussian
limit and moment asymptotics. For $y\ge\sqrt N$ the logarithmic
fit in \eqref{eq:logfit} gives the additional upper bound
$O_r(L^{-r})+\Pp(P^+(x)>y)$. In particular the order changes by
$y=2N/9$. What is the leading term at a fixed $1/2<\theta<1$?

Even at the original cutoff, the normalization matters beyond
first order. Mertens' theorem gives
\[
   B_N=t-\sum_{q\mid N,\ q\ {\rm prime}}\frac1q+O(1),
   \qquad S=\sum_{q\in\Q}\frac1{q-2}=B_N+O(1).
\]
The sum over $q\mid N$ is at most $\log t+O(1)$ by splitting at
$L^2$, and reaches $\log t+O(1)$ along primorials by the prime
number theorem. Thus replacing $1/(1+S)$ by $1/t$ can itself
change a proposed second term by order $(\log t)/t^2$.
It would be useful to determine the size and sign of the
arithmetic correction to the independent optimum.

There is also an equivalent centered problem. Since
$\omega_{\Q}/\sqrt t$ is in the approximating space, translation
inside that space and homogeneity give
\[
 \inf_a\norm{K_a-Z_N}_r
   =\frac{B_N}{\sqrt t}\inf_a\norm{K_a-1}_r
   \longrightarrow \norm{G}_r .
\]
The zero fit is consequently asymptotically optimal for $Z_N$.
Including prime complements at the original cutoff is covered by
the exact identity in Section~\ref{sec:intro}. Other intervals,
fixed shifts $p+h$, or separate weights on prime powers would
require checking the local densities, the range of products and
the treatment of repeated factors in those settings.

\subsection{What second moments can prove directly}
For a quadratic loss only the one- and two-column counts enter
the normal equations. On the integers, the variance problem
studied by Hildebrand \cite{HilVar} admits a particularly simple
comparison here. Take a uniform integer $n\le X_0$, primes
$q\le\sqrt{X_0}$, and the independent model of means $1/q$.
Write $F_0$ for its mean squared loss and $D=\sum a_q^2/q$.
Every one- or two-prime frequency has error $O(1/X_0)$ by counting
multiples. Since $F_0\ge D/2$ and
$\sum_{q\le\sqrt{X_0}}q\ll X_0/\log X_0$, the total error is
\[
 \ll \frac{\sum|a_q|+(\sum|a_q|)^2}{X_0}
 \ll \sqrt{\frac{D}{X_0\log X_0}}+\frac D{\log X_0}
 \ll \frac{F_0}{\log X_0}+\frac1{X_0}.
\]
This comparison is uniform in the signs and sizes of the weights.
Minimizing and using the independent calculation of Section~\ref{sec:intro}
gives an optimum asymptotic to
$(1+\sum_{q\le\sqrt{X_0}}1/(q-1))^{-1}$.

\medtitle{A short-range calculation on reflected primes}
For $y=N^{1/4-\eta}$ with fixed $0<\eta<1/4$, the quadratic
comparison can also be made directly. We include details since
a large individual coefficient need not be controlled by an
unweighted average of discrepancies. All primes here lie in
$\Q$ and are at most $y$. Write
$\Delta(d)=|\ee\I_{d\mid x}-\pi_d|$ for $d>1$. Call a prime bad
if $\Delta(q)>L^{-2}\pi_q$. By \eqref{eq:bv} their total mass is
$O_A(L^{-A})$ for every $A>0$. Write $K_g$ for the fit on good
columns, $D=\sum_g a_q^2\pi_q$ and $F_g$ for its independent
squared loss. We have $F_g\ge D/2$.

For distinct good primes, Brun--Titchmarsh and \eqref{eq:bv} give
the squared Hilbert--Schmidt bound
\[
 \sum_{q\ne q'}\frac{\Delta(qq')^2}{\pi_q\pi_{q'}}
       \ll\sum_{q\ne q'}\Delta(qq')\ll_A L^{-A}.
\]
Cauchy's inequality against $(|a_q|\sqrt{\pi_q})_q$ bounds the
off-diagonal error by $O_A(DL^{-A})$ after doubling the saving.
The same argument with $\Delta(q)^2/\pi_q$ gives linear error
$O_A(\sqrt D\,L^{-A})$. The good diagonal costs at most $L^{-2}D$
and the constant term costs $O(t/L)$.

On rows missing the bad primes, $K_a=K_g$. The contribution to
$\ee(1-K_g)^2$ of rows hitting any bad prime is
$O_A((1+tD)L^{-A})$. Indeed, bound their indicator by the sum
over bad divisors, use $(1-K_g)^2\le2+2K_g^2$, and expand the
square with absolute values. Every product involves one bad and
at most two distinct good primes, hence is at most $N^{3/4}$.
Brun--Titchmarsh bounds each count by a constant times the product
of its distinct local densities. The remaining sums are bounded
by $D+(\sum_g |a_q|\pi_q)^2\ll(1+t)D$. It follows that
\[
 \ee(1-K_a)^2\ \ge\ (1-o(1))F_g-o(1/t)\ \ge\ (1-o(1))/t .
\]
The matching upper bound follows from equal weights. This calculation
shows exactly where the available level stops controlling the
off-diagonal sum when the cutoff increases.

\subsection{An odd test and a stronger probabilistic question}
Write $g_r(z)=|z|^{r-1}\sgn z$ for $z\ne0$, and $g_r(0)=0$.
For any joint limit in Proposition~\ref{prop:cond} with
$\E|R|^r<\infty$, oddness gives
\[
 \E[Rg_r(G)]=\E[(G+\E R)g_r(G)]=m_r.
\]
H\"older's inequality gives $\norm{R}_r\ge m_r^{1/r}$, using
$\norm{g_1}_\infty=1$ at the endpoint. This yields the same lower
bound as conditional Jensen. For $r>1$ and bounded $\E|R_N|^r$
one also has $\E[R_N g_r(Z_N)]\to m_r$. Indeed on an event $E$
the absolute integral is bounded by
$\norm{R_N}_r(\E[|Z_N|^r\I_E])^{1-1/r}$, which is uniformly small
for small probabilities by Lemma~\ref{lem:joint}. At $r=1$ passage
to the limit is justified if the residuals are uniformly integrable,
as they are for near minimizers by Theorem~\ref{thm:general}.
The lower bound itself needs only the identity in the limit.

Is $R-G$ independent of $G$ in every joint limit of tight
residuals? Independence would control interval probabilities by
conditioning on the shift and using unimodality of the normal
density. The sign example in Section~\ref{sec:convex} shows the
gap between this question and conditional means. For $0<r<1$,
Theorem~\ref{thm:prop} and equal weights give the order $t^{-r/2}$,
but the sharp constant is open here. The optimal small-ball
probability over \emph{all} weights is a separate question, since
choices such as $e_3$ for $3\nmid N$ give nontight residuals.

\subsection{Large powers and the uniform norm}
The power asymptotic cannot hold uniformly in $r$. The zero fit
gives loss at most one, while Stirling's formula yields
$m_rt^{-r/2}\sim\sqrt2\,(r/(et))^{r/2}$ as $r\to\infty$.
How far can $r$ grow with $N$ before the fixed-power estimate fails?

For the uniform norm, suppose the observed supports include the
$k$ singletons $\{q_i\}$ and also $\{q_1,\ldots,q_k\}$. If the
maximum error is $\delta$, then $a_{q_i}\ge1-\delta$ and
$k(1-\delta)\le1+\delta$, so
\[
                   \norm{1-K_a}_\infty\ge\frac{k-1}{k+1}.
\]
The choice $a_{q_i}=2/(k+1)$ attains equality on this subsystem.
Establishing such patterns for arbitrarily large fixed $k$ at all
sufficiently large centers would force the full minimax error to
tend to one. The arithmetic existence of the patterns is an
additional problem.

\appendix
\section{A second proof using complementary divisors}\label{app:alt}

This argument uses the prime counts of Section~\ref{sec:arith} and
an involution on the divisors of a squarefree integer. The table
indicates which conclusions can be obtained without the sparse
comparison of Section~\ref{sec:dom}.

\begin{center}
\small
\begin{tabular}{@{}p{.35\linewidth}p{.61\linewidth}@{}}
\toprule
Conclusion & Inputs for the alternative proof\\
\midrule
Theorem~\ref{thm:sparse}
 & Lemmas~\ref{lem:pairs}--\ref{lem:small}, \ref{lem:hit}--\ref{lem:affine}
   and the three steps in Sections~\ref{app:finite}--\ref{app:scales}.\\[3pt]
Theorem~\ref{thm:prop}
 & The preceding result and the argument with
   Lemmas~\ref{lem:large}--\ref{lem:split} in Section~\ref{sec:sparse}.\\[3pt]
Theorems~\ref{thm:main} and \ref{thm:stable} for $r=2$
 & Section~\ref{sec:quad}, including the full logarithmic range of
   Bombieri--Vinogradov, and Lemma~\ref{lem:replace}.\\[3pt]
General losses and duality
 & The proof still uses Corollary~\ref{cor:tuple} to verify
   \eqref{eq:marktuple} in Section~\ref{sec:clusters}.\\
\bottomrule
\end{tabular}
\end{center}
In particular the first three rows require no convolution estimate.
We first show that a hypothetical sparse approximation can use
finitely many rational weights, all on primes of positive exponent.
It would force the averages of a signed divisor measure on opposite
sides of $1/2$ to differ. A second-moment estimate at several
scales rules out this difference.

\subsection{Reduction to finitely many fixed values}\label{app:finite}
\begin{lemma}[Fixed weights at positive exponents]\label{lem:fixed}
If \eqref{eq:forbid} holds on a sequence, then along a subsequence
there are a fixed $\theta>0$ and weights $c_q$ from a fixed finite
set of rational numbers, zero outside
$\B\cap(N^\theta,\sqrt N]$, such that for
$C(n)=\sum_{q\in\Q}c_qD_q(n)$ we have
$\Pp(C(x)=1)\to1$ and $\E|C(x)-1|^2\to0$.
\end{lemma}
\begin{proof}
Assume \eqref{eq:forbid} along a sequence, write
$H_0(x)=\sum_{q\in\B}a_qD_q(x)$, $M_0(x)=\sum_{q\in\B}D_q(x)$,
and keep $\sum_{\B}\pi_q\le M$. Fix $\eps_N\downarrow0$ so that
$\mathcal E=\{|H_0-1|>\eps_N\}$ has probability $o(1)$.
By \eqref{eq:one} and \eqref{eq:Jmom}, all but $o(1)$ of the
reciprocal mass is on primes satisfying
\begin{equation}\label{eq:goodcol}
       \Pp(D_q=1)\ge1/(2q),\qquad
       \Pp(\mathcal E\mid D_q=1)\le1/8 .
\end{equation}
Indeed $\E[M_0\I_{\mathcal E}]=o(1)$. We call such primes good.

\medtitle{A conditional bound}
For every $q$ satisfying just the first part of \eqref{eq:goodcol},
we have $\E[M_0\mid D_q=1]\ll_M1$. For other primes
$r\le N^{2/5}$ this follows by Brun--Titchmarsh applied to
$qr\le N^{9/10}$. At most two prime factors of $x$ exceed $N^{2/5}$.
Choose $K_0$ fixed so that $\Pp(M_0>K_0\mid D_q=1)\le1/8$.

\medtitle{Almost complete products}
Given $D_q=1$, let $S(x)=\{r\in\B\mathbin{\backslash}\{q\}:D_r(x)=1\}$
and put $D=q\prod_{r\in S(x)}r$. For each fixed $0<\alpha<1/100$,
\begin{equation}\label{eq:fullprod}
  \Pp(M_0\le K_0,\ D>N^{1-\alpha}\mid D_q=1)
                     \ll_{M,K_0}\alpha .
\end{equation}
Indeed, $q\le\sqrt N$ leaves a product exceeding $N^{1/2-\alpha}$
among at most $K_0$ other primes. As $\alpha<1/100$, some
$r\in S(x)$ exceeds $N^{0.48/K_0}$. Write $D=qbr$, $x=qbmr$ with $m<N^\alpha$.
For fixed $q,b,m$ admitting such an $r$ we have
$N/(qbm)>N^{0.48/K_0}$. Apply \eqref{eq:pairs} to $r$ with
multiplier $qbm$, then divide by $|U|\Pp(D_q=1)$. Use
$\ph(qbm)\ge\ph(q)\ph(b)\ph(m)$ and
\[
 \sum_b\frac1{\ph(b)}\le\prod_{r\in\B}(1+\pi_r)\le e^M,
 \quad
 \sum_{\substack{m\le N^\alpha\\(m,N)=1}}\frac1{\ph(m)}
 \le\prod_{\substack{\ell\le N^\alpha\\\ell\nmid N}}
           \left(1+\frac{\ell}{(\ell-1)^2}\right)
 \ll\alpha L\frac{\ph(N)}N .
\]
Here $b$ ranges over squarefree products from $\B$. The last bound
follows by comparison with Mertens' product. The primes dividing $N$
above $N^\alpha$ cost a factor $1+o_\alpha(1)$. This proves
\eqref{eq:fullprod} with a constant independent of $\alpha$ once
$N$ is large enough for that $\alpha$.

Fix $\alpha$ so small that the probability in \eqref{eq:fullprod}
is at most $1/8$. For a prescribed $S\subseteq\B\mathbin{\backslash}\{q\}$
put $d_S=q\prod_{r\in S}r$. Whenever $d_S\le N^{1-\alpha}$,
\begin{equation}\label{eq:specified}
 \Pp(S(x)=S\mid D_q=1)
 \le \Pp(S\subseteq S(x)\mid D_q=1)
 \le C_\alpha\prod_{r\in S}\pi_r .
\end{equation}
In fact the middle probability is
$\Pp(\{x:d_S\mid x\})/\Pp(D_q=1)$. This ratio is
$\ll_\alpha q/\ph(d_S)$ by Brun--Titchmarsh and the first
inequality in \eqref{eq:goodcol}. This proves the bound since
$q/(q-1)\le 3/2$.

\medtitle{A bounded number of representatives}
For a good $q$, condition on $D_q=1$. Except on events of total
conditional probability at most $3/8$ we have
$|H_0-1|\le\eps_N$, $M_0\le K_0$ and $D\le N^{1-\alpha}$.
Thus with probability at least $5/8$ the set $S=S(x)$ satisfies
the size restriction on $d_S$ and
$1-\sum_{r\in S}a_r\in[a_q-\eps_N,a_q+\eps_N]$.
Summing \eqref{eq:specified} over these exact hit sets shows
that the measure
\[
     \sum_{S\subseteq\B}\left(\prod_{r\in S}\pi_r\right)
                            \delta_{1-\sum_{r\in S}a_r}
\]
has mass at least $5/(8C_\alpha)$ on every such interval, while
its total mass is at most $e^M$. Lemma~\ref{lem:hit} supplies
at most $8C_\alpha e^M/5$ representatives meeting all the intervals.

Assign each good prime to a representative it contains, setting
coefficients on the omitted columns to zero. If $n(x)$ is the vector
of hit counts by representative and $A_N$ is the corresponding
vector of values, then $n(x)\cdot A_N\xtoP1$, since the new error
is at most $M_0\eps_N$ off a set of probability $o(1)$. Pad the
vectors by zeros to a fixed dimension. Their counts are tight.
Take a subsequential limit distribution on integer vectors.
The homogeneous case of Lemma~\ref{lem:affine} gives a fixed
rational vector $A$ with $n(x)\cdot A=1$ with probability $1-o(1)$.
Assign the corresponding fixed values $c_q$ on good columns and
zero elsewhere. Thus
\begin{equation}\label{eq:fixed}
 C(x)=\sum_q c_q D_q(x),\qquad
 \Pp(C=1)=1-o(1),\qquad \E|C-1|^2=o(1).
\end{equation}
The last assertion uses the fourth moment bound \eqref{eq:Jmom}.
All subsequent assertions in this proof and in
Sections~\ref{app:midpoint}--\ref{app:scales} are along this
subsequence. This suffices for the contradiction.

\medtitle{Eliminating small primes}
For a fixed nonzero value $a$ put
$J_a=\{q:c_q=a,\ u_q\le\theta\}$ with $0<\theta<1/100$.
The covariance of $C$ with $\sum_{q\in J_a}D_q$ is $o(1)$ by
\eqref{eq:fixed}. For $q\in J_a$ and distinct active
$r\le N^{1/2-2\theta}$, the sum of absolute discrepancies from
the product probabilities is $o(1)$ by \eqref{eq:bv} and
\eqref{eq:one}. Each modulus occurs at most twice, and the sum of
the product probabilities is bounded. For larger $r$ we still have
$qr\le N^{0.51}$. By Brun--Titchmarsh the absolute covariance
for each such pair is $O(1/(qr))$. Mertens' theorem gives
\[
 \sum_{N^{1/2-2\theta}<r\le\sqrt N}\frac1r
   \le -\log(1-4\theta)+o(1)\ll\theta+o(1)
\]
over primes, uniformly in the leading constant for
$0<\theta<1/100$. For the diagonal terms use \eqref{eq:one} to
replace $\operatorname{Var}(D_q)$ by $\pi_q(1-\pi_q)$ in the
sum. Let $A_*$ and $a_*$ be the largest and smallest absolute
nonzero values in the fixed list. We obtain, with an absolute
constant $C_*>0$,
\[
 \frac{|a|}{2}\sum_{q\in J_a}\frac1q
 \le |a|\sum_{q\in J_a}\pi_q(1-\pi_q)
 \le C_* A_* \theta\sum_{q\in J_a}\frac1q+o_\theta(1).
\]
Here $\pi_q(1-\pi_q)\ge1/(2q)$. Fix $\theta$ so that
$C_* A_*\theta\le a_*/4$. Subtracting the term on the right
gives $\sum_{q\in J_a}1/q=o(1)$ for every nonzero $a$. The
finite union of these columns has reciprocal mass $o(1)$ and,
by Brun--Titchmarsh, is hit with probability $o(1)$. Setting
their coefficients to zero therefore preserves the probability
assertion in \eqref{eq:fixed}. The fourth moment bound
\eqref{eq:Jmom} and Cauchy's inequality preserve the $L^2$
assertion as well. We now have $c_q=0$ unless
$N^\theta<q\le\sqrt N$ and $|C(n)|\ll_\theta1$ for $n\le N$,
with implicit dependence also on the fixed list of values.
\end{proof}

\subsection{Two sides of the midpoint}\label{app:midpoint}
The key is to sample \emph{divisors} of $x$, weighting a divisor
$d$ by $C(d)$ and locating it at $u_d$. On the left of $1/2$ the
level of distribution permits a calculation. The right side can
then be read from complementary divisors, because their two weights
sum to $C(x)$, which is almost always one. Just below $1/2$ the
weighted average nearly accounts for the entire unweighted average.
Its reflected counterpart must therefore be small. We test this
prediction with smooth bumps of total integral one. The local
picture, with $a=1/2$, is
\[
 \begin{array}{c@{\quad}c@{\quad}c}
   (a-2h,a-h) & a & (a+h,a+2h)\\
   b_1+O(h)&\longleftrightarrow&O(h).
 \end{array}
\]
These are two nearby averages after passage to the limits.
No piecewise-constant density on the full exponent range is assumed.

Fix $0<\delta<\theta/2$. Recall that $u_m=(\log m)/L$ and define
\[
 \D_\delta(n)=\{d\mid n:d\text{ squarefree},\ \ell\mid d
                         \ \Rightarrow\ \ell>N^\delta\},\qquad
 R_\delta(n)=\prod_{\substack{\ell\mid n\\\ell>N^\delta}}\ell .
\]
Include $1$ in $\D_\delta(n)$. These are exactly the divisors of
$R_\delta(n)$, so $\tau_\delta(n):=|\D_\delta(n)|\le 2^{1/\delta}$
for $n\le N$. By Mertens' theorem,
\[
   M_\delta=\prod_{\substack{N^\delta<\ell\le N\\\ell\nmid N}}
                   (1+1/(\ell-1))\sim 1/\delta
\]
for fixed $\delta$ as $N\to\infty$. For a bounded Lipschitz test
$\psi$ let
\begin{align*}
 F_\delta(\psi)&=M_\delta^{-1}\E
                     \sum_{d\in\D_\delta(x)}\psi(u_d),\\
 T_\delta(\psi)&=M_\delta^{-1}\E
                     \sum_{d\in\D_\delta(x)}C(d)\psi(u_d).
\end{align*}
All limits in this argument take $N\to\infty$ first and
$\delta\downarrow0$ second. Test functions are fixed during these
two limits.
Choose a nonnegative smooth function $\phi$ compactly supported in
$(1,2)$ with integral one, and for small fixed $h>0$ set
\[
 \psi_h(v)=h^{-1}\phi((a-v)/h),\qquad
 \check\psi_h(v)=\psi_h(1-v),\qquad g_h=\psi_h-\check\psi_h .
\]
\begin{lemma}[A forced jump]\label{lem:jump}
For $C$ as in Lemma~\ref{lem:fixed}, with $b_1=e^{-\gamma}$ and
$\gamma$ Euler's constant, we have
\[
 \limsup_{\delta\downarrow0}\limsup_{N\to\infty}
 \big(|T_\delta(\psi_h)-b_1|+|T_\delta(\check\psi_h)|\big)\ll h.
\]
In particular the difference of these averages stays separated
from zero for all sufficiently small $h$.
\end{lemma}
\begin{proof}
\medtitle{The measure to the left of the midpoint}
Suppose first that $\psi$ has compact support in $(0,1/2)$.
All contributing $d$ satisfy $1<d\le N^{1/2-c_\psi}$ for a
fixed $c_\psi>0$. Write $\mathcal L_\delta$ for the primes in
$(N^\delta,N]$ not dividing $N$ and $\mathcal R_\delta$ for all
squarefree products of these primes. For $b(d)=1$ or $C(d)$
we have
\[
 \frac1{M_\delta}\E\sum_{d\in\D_\delta(x)}b(d)\psi(u_d)
  =\sum_{d\in\mathcal R_\delta}
          \frac{b(d)\psi(u_d)}{M_\delta\ph(d)}+o(1).
\]
Indeed, interchange the sums and apply \eqref{eq:bv} to each
divisibility probability in aggregate. The coefficients on the
indicated support are bounded independently of $N$. The main term
is bounded since $\sum_{d\in\mathcal R_\delta}1/\ph(d)=M_\delta$,
so replacing $P/|U|$ by one costs $o(1)$.

For $\ell\in\mathcal L_\delta$ take independent Bernoulli variables
$B'_\ell$ of means $1/\ell$, and put $D'=\sum_\ell u_\ell B'_\ell$.
The probability that the selected primes have product $d$ is
$1/(M_\delta\ph(d))$, since the odds are $1/(\ell-1)$. Thus
\begin{align}
 F_\delta(\psi)&=\E_{\Ind}\psi(D')+o(1),\notag\\
 T_\delta(\psi)&=\sum_{q\in\Q}\frac{c_q}{q}\,
              \E_{\Ind}\psi(u_q+D')+o(1).\label{eq:odds}
\end{align}
For the second line, expand $C(d)$ and condition on $B'_q=1$.
The other exponents have sum $D'_{-q}=D'-u_q B'_q$ with their
unconditioned law. Replacing $\psi(u_q+D'_{-q})$ by
$\psi(u_q+D')$ in the unconditioned average costs at most
$2\|\psi\|_\infty\sum_q |c_q|/q^2=o(1)$ after weighting by
$c_q/q$, since $c_q=0$ for $q\le N^\theta$.

For $\lambda>0$ let $D_\lambda$ have the generalized Dickman
distribution, realized as the sum of the points of a scale-invariant
Poisson process of intensity $\lambda\dd v/v$ on $(0,1]$
(see \cite{ABT}). The sum
has finite expectation $\lambda$ and Laplace transform
\[
  \mathcal L_\lambda(s)
  =\exp\left(\lambda\int_0^1(e^{-sv}-1)\frac{\dd v}v\right).
\]
By expanding the logarithm of the transform for $D'$ and using
Mertens' theorem on fixed subintervals of the exponent range,
$D'$ converges for fixed $\delta$ to the analogous sum on
$[\delta,1]$ with $\lambda=1$. The quadratic error is
$O(\sum_{\ell>N^\delta}\ell^{-2})=o(1)$ and deleting the primes
dividing $N$ costs $o(1)$. Letting $\delta\downarrow0$ gives
$D_1$. The convergence against the translates $\psi(s+\cdot)$
is uniform for $s\in[0,1/2]$ by a finite net and the common
Lipschitz bound.

The law $\mu_\lambda$ of $D_\lambda$ has density
\begin{equation}\label{eq:density}
       b_\lambda v^{\lambda-1}\quad(0<v<1),\qquad
       b_\lambda=\frac{e^{-\gamma\lambda}}{\Gamma(\lambda)} .
\end{equation}
Indeed, differentiation and uniqueness of Laplace transforms give
the equality of finite measures
\[
 v\mu_\lambda(\dd v)
   =\lambda\mu_\lambda([v-1,v])\dd v .
\]
More explicitly, the transform of the measure on the right is
$\lambda\mathcal L_\lambda(s)\int_0^1 e^{-su}\dd u
=-\mathcal L_\lambda'(s)$. Thus the law is absolutely continuous
away from zero. There is no atom at zero, since having no points
on $[\delta,1]$ has probability $\delta^\lambda$. For the
distribution function $F$ we obtain $vF'(v)=\lambda F(v)$
almost everywhere on $(0,1)$. Hence $v^{-\lambda}F(v)$ is
constant there. To identify the constant in the density, use
\[
 \int_0^s(1-e^{-u})\frac{\dd u}{u}
    =\log s+\gamma+\int_s^\infty e^{-u}\frac{\dd u}{u}
\]
(see \cite[Eq.~6.2.4]{DLMF}). Thus $s^\lambda\mathcal L_\lambda(s)
\to e^{-\gamma\lambda}$. On integrating the density over $(0,1)$
against $s^\lambda e^{-sv}$, the limit is
$b_\lambda\Gamma(\lambda)$ by substitution. The part on $[1,\infty)$
is exponentially small, proving \eqref{eq:density}.

Here and below $h$ is held fixed in the first two limits.
By \eqref{eq:fixed} and \eqref{eq:one},
$\sum c_q/q=1+o(1)$, since
$\sum |c_q|(\pi_q-1/q)=o(1)$. Moreover $\sum|c_q|/q=O(1)$,
so the uniform estimate for translates allows $D_1$ to replace
$D'$ in the weighted sum in \eqref{eq:odds} in the iterated
limit. This does not require convergence of the signed coefficient
measures. For $0\le s\le a-2h$, the support of
$v\mapsto\psi_h(s+v)$ lies in $(0,1)$ and its integral is one.
Thus $\E\psi_h(s+D_1)=b_1$ by \eqref{eq:density}. For the
remaining $s\in[a-2h,a]$ this expectation lies in $[0,b_1]$.
Mertens' theorem bounds the sum of $|c_q|/q$ in that band by
$O(h)+o(1)$ with a constant independent of small $h$. Hence
\begin{equation}\label{eq:left}
 \lim_{\delta\downarrow0}\lim_{N\to\infty}F_\delta(\psi_h)=b_1,
 \qquad
 \limsup_{\delta\downarrow0}\limsup_{N\to\infty}
                |T_\delta(\psi_h)-b_1|\ll h .
\end{equation}

\medtitle{The error in reflection}
Pairing $d$ with $R_\delta(x)/d$ gives
\[
 \tau_\delta(x)\le 2\sum_{\substack{d\in\D_\delta(x)\\d\le\sqrt N}}1,
 \qquad
 \E\tau_\delta(x)\ll
    \sum_{d\in\mathcal R_\delta}\frac1{\ph(d)}=M_\delta .
\]
The first inequality uses $R_\delta(x)\le x<N$, and the second
uses Brun--Titchmarsh before extending the nonnegative sum.
For a prime $\ell\le N^\delta$ the same pairing gives
$\E[\tau_\delta(x)\I_{\ell\mid x}]\ll M_\delta/(\ell-1)$.
Indeed the contribution vanishes if $\ell\mid N$ and otherwise
$(\ell,d)=1$ and $\ell d\le N^{0.51}$ in the restricted sum.
Consequently
\[
 \frac1{M_\delta}\E\left[\tau_\delta(x)
               \sum_{\substack{\ell\le N^\delta\\\ell\mid x}}u_\ell\right]
 \ll \sum_{\ell\le N^\delta}\frac{\log\ell}{(\ell-1)L}
 \ll\delta+O(1/L).
\]
The exact missing exponent is
\[
 1-u_{R_\delta(x)}=(1-u_x)
 +\sum_{\substack{\ell\le N^\delta\\\ell\mid x}}u_\ell
 +\sum_{\ell^b\mid x,\ b\ge2}u_\ell .
\]
The last sum counts every copy beyond the first. Its expectation
is $o(1)$ by the proof of Lemma~\ref{lem:large}. At fixed $\delta$
this remains $o(1)$ after multiplication by $\tau_\delta(x)$,
using $2^{1/\delta}$. Since $1-u_x=O(1/L)$, we obtain
\begin{equation}\label{eq:miss}
 \limsup_{N\to\infty}\frac1{M_\delta}
       \E[\tau_\delta(x)(1-u_{R_\delta(x)})]\ll\delta .
\end{equation}
For $e=R_\delta(x)/d$, the identity $C(d)+C(e)=C(x)$ holds
because every active prime is larger than $N^\theta>N^\delta$
and is counted only once. Also $1-u_d=u_e+(1-u_{R_\delta(x)})$.
The Lipschitz bound gives
\begin{align*}
 &\left|T_\delta(\check\psi_h)-
 \frac1{M_\delta}\E\sum_{e\in\D_\delta(x)}
      (C(x)-C(e))\psi_h(u_e)\right|\\
 &\hspace{28mm}\ll_\theta
 \frac{\norm{\psi_h'}_\infty}{M_\delta}
   \E[\tau_\delta(x)(1-u_{R_\delta(x)})].
\end{align*}
Replacing $C(x)$ by one costs at most a constant times
$\|\psi_h\|_\infty 2^{1/\delta}\Pp(C\ne1)/M_\delta=o_{\delta,h}(1)$.
Thus \eqref{eq:miss} yields
\[
 T_\delta(\check\psi_h)=F_\delta(\psi_h)-T_\delta(\psi_h)
                              +O_h(\delta)+o_{\delta,h}(1).
\]
The Lipschitz constant here can grow as $h\downarrow0$. This is why
we first let $N\to\infty$ and then $\delta\downarrow0$ at fixed $h$.
Since $T_\delta(g_h)=T_\delta(\psi_h)-T_\delta(\check\psi_h)$,
\eqref{eq:left} now forces the jump
\begin{equation}\label{eq:jump}
 \limsup_{\delta\downarrow0}\limsup_{N\to\infty}
                      |T_\delta(g_h)-b_1|\ll h .
\end{equation}
\end{proof}

\subsection{Averaging over scales rules out a jump}\label{app:scales}
The jump in Lemma~\ref{lem:jump} has a fixed sign at every small
scale. We test the average of the antisymmetric bumps, keeping
cancellation inside the divisor sum before taking absolute values.
Squaring introduces two divisors of the same integer. Their shared
prime factors produce a common random summand, while the factors
in just one divisor smooth each bump by a kernel of order
$v^{-1/2}$. The resulting correlations decay with the ratio of
the scales. A fixed jump survives averaging, but the second-moment
bound tends to zero.

\begin{lemma}[Cancellation across scales]\label{lem:scales}
For $h_j=4^{-j-3}$ and $g^{(K)}=K^{-1}\sum_{j=1}^K g_{h_j}$,
\[
 \limsup_{\delta\downarrow0}\limsup_{N\to\infty}
             |T_\delta(g^{(K)})|\ll_\theta K^{-1/2}.
\]
Only the support and boundedness conclusions for $c_q$ of
Lemma~\ref{lem:fixed} are needed here. The constant can depend on
the finite list of weights and the chosen bump.
\end{lemma}
\begin{proof}
Let $g$ be real, bounded and Lipschitz on $\R$, with $g(1-v)=-g(v)$.
Expand $C(d)$ in $T_\delta(g)$. For each active $q$ the divisors
$d$ with $q\mid d$ correspond to complementary divisors $e$ with
$q\nmid e$. By \eqref{eq:miss}, replacing $g(u_d)$ by $-g(u_e)$
costs $O_g(\delta)+o_{\delta,g}(1)$ since the number of active
prime factors is bounded. Rows with $q^2\mid x$, $q>N^\theta$,
number $O(N^{1-\theta})$ in total and may be neglected at fixed
$\delta$. On writing $x=qm$, the divisors $e$ now run over
$\D_\delta(m)$. In particular the inner sum no longer reads $q$.
Set
\[
       G_g(m)=\frac1{\tau_\delta(m)}
                         \sum_{e\in\D_\delta(m)} g(u_e).
\]
Taking absolute values only after this sum has been formed and
counting the primes $q,N-mq$ by \eqref{eq:pairs} gives
\begin{align}
 |T_\delta(g)|
 &\le \frac{C_\theta N}{\ph(N)L M_\delta}
       \sum_{\substack{m\ge1,\ P^+(m)\le N\\(m,N)=1}}
           \frac{\tau_\delta(m)}{\ph(m)} |G_g(m)|
       +O_g(\delta)+o_{\delta,g}(1).                 \label{eq:qsel}
\end{align}
Indeed, for every $m$ with any candidates, $N/m>N^\theta$.
Bound $|c_q|$ by its fixed maximum, drop the restriction on the
prime $q$ in the count, and then extend the nonnegative outer sum
over $m$. The constants in the main bound are independent of
$\delta$ and $g$.

Normalize the weights $\tau_\delta(m)/\ph(m)$ in this sum to
a probability $\mathbb Q_\delta$. The local factors for
$\ell\nmid N$ are $1+\ell/(\ell-1)^2$ up to $N^\delta$ and
$1+2\ell/(\ell-1)^2$ beyond. Comparing with Mertens' product,
the total mass is $\ll L(\ph(N)/N)M_\delta$, with an absolute
constant. Thus
\begin{equation}\label{eq:gsel}
 |T_\delta(g)|\le C'_\theta
        \left(\E_{\mathbb Q_\delta}|G_g(m)|^2\right)^{1/2}
              +O_g(\delta)+o_{\delta,g}(1).
\end{equation}

Under $\mathbb Q_\delta$ prime divisibilities are independent.
For $N^\delta<\ell\le N$, $\ell\nmid N$, the hit probability is
$2\ell/(\ell^2+1)$. Given $m$, draw $e,e'$ independently and
uniformly from $\D_\delta(m)$. Each hit prime above $N^\delta$
is in both, in the first alone, in the second alone, or in neither,
with equal probabilities. For the first three exponent sums the
joint Laplace transform has local factor
\[
             1+\frac{2\ell}{4(\ell^2+1)}
                     \sum_{i=1}^3(e^{-s_i u_\ell}-1).
\]
The argument preceding \eqref{eq:density} gives, in the prescribed
order of limits, three independent copies $X_0,Y_0,Z_0$ of
$D_{1/2}$. For real $g$ this gives
\begin{align}
 \lim_{\delta\downarrow0}\lim_{N\to\infty}
           \E_{\mathbb Q_\delta}|G_g(m)|^2
 &=\E[g(X_0+Y_0)g(X_0+Z_0)]\notag\\
 &=\E\left|\E[g(X_0+Y_0)\mid X_0]\right|^2. \label{eq:overlap}
\end{align}
In particular the two divisor sizes share the summand $X_0$.

Let $A_h(x)=\E g_h(x+Y_0)$. Since $g_h$ is supported in $(0,1)$,
\eqref{eq:density} gives, for $x\ge0$,
\[
      A_h(x)=b_{1/2}\int_x^\infty g_h(v)(v-x)^{-1/2}\dd v .
\]
This vanishes for $x>a+2h$ and is $O(h^{-1/2})$ for $|x-a|\le4h$.
For $x<a-4h$ subtract $(a-x)^{-1/2}$ from the kernel, using
$\int g_h=0$, to get $O(h(a-x)^{-3/2})$. Integrating against
the density of $X_0$ on $(0,1)$ gives
$\|A_h\|_\infty\ll h^{-1/2}$ and $\E|A_h(X_0)|\ll\sqrt h$.
For the latter bound split at $a/2$, using integrability of
$x^{-1/2}$ near zero and boundedness near $a$. Thus for $h'\le h$,
\[
                |\E A_{h'}(X_0)A_h(X_0)|\ll\sqrt{h'/h}.
\]
Take $g=g^{(K)}$. The right side of \eqref{eq:overlap} is
$\ll K^{-2}\sum_{i,j=1}^K 2^{-|i-j|}\ll 1/K$. The bound follows
from \eqref{eq:gsel} with $K$ held fixed through both limits.
\end{proof}

\begin{proof}[Second proof of Theorem~\ref{thm:sparse}]
An approximation as in \eqref{eq:forbid} would yield the fixed
weights in Lemma~\ref{lem:fixed}. Averaging \eqref{eq:jump} from
Lemma~\ref{lem:jump} at the $K$ scales gives
\[
 \limsup_{\delta\downarrow0}\limsup_{N\to\infty}
 |T_\delta(g^{(K)})-b_1|\ll K^{-1}\sum_{j=1}^K h_j\ll K^{-1}.
\]
Together with Lemma~\ref{lem:scales} this implies
$b_1\ll_\theta K^{-1}+K^{-1/2}$. Letting $K\to\infty$ last
contradicts $b_1=e^{-\gamma}>0$.
\end{proof}

\subsection{Replacement for the quadratic proof}\label{app:quad}
We supply the one technical step deferred from Section~\ref{sec:quad}.
Only the column estimates in the proof of Lemma~\ref{lem:fixed}
will be used here. In particular no sparse approximation is assumed.

\begin{lemma}[Quadratic replacement]\label{lem:replace}
Suppose $\B\subseteq\Q$ has bounded reciprocal mass and
$Z=\sum_{q\in\B}z_q D_q$ satisfies $\E Z^2=O(1)$. Along a further
subsequence of every subsequence there exist real coefficients
$b_q$ satisfying \eqref{eq:Zprime}. No bound on the individual
$z_q$ is required.
\end{lemma}
\begin{proof}
Set $M_0=\sum_{q\in\B}D_q$. Call a prime good if it satisfies the first inequality
in \eqref{eq:goodcol}. The omitted primes have total reciprocal mass
$o(1)$. As in Appendix~\ref{app:finite}, choose $K_0$ and $\alpha$,
and for each good prime use the radius
\[
        R_q=3\big(\E[Z^2\I_{M_0\le K_0}\mid D_q=1]\big)^{1/2}.
\]
The conditional probability of $M_0\le K_0$ and $|Z|>R_q$ is at most
$1/9$, including the case $R_q=0$. Also
\[
      \sum_{q\ \mathrm{good}}\frac{R_q^2}q
      \le18\E[M_0 Z^2\I_{M_0\le K_0}]\ll K_0 .
\]
Conditionally on a good hit the event $M_0\le K_0$, $|Z|\le R_q$,
$D\le N^{1-\alpha}$ has probability at least $1-1/8-1/9-1/8$
by \eqref{eq:fullprod} and the choice of $K_0$. As in the proof of
Lemma~\ref{lem:fixed}, sum \eqref{eq:specified} over the possible
companion sets. Each interval $[z_q-R_q,z_q+R_q]$ then has mass
bounded below under the common measure
\[
  \sum_{S\subseteq\B}\left(\prod_{r\in S}\pi_r\right)
                         \delta_{-\sum_{r\in S}z_r}
\]
of total mass at most $e^M$, where $M$ bounds $\sum_{\B}\pi_q$.
By Lemma~\ref{lem:hit} we may write $z_q=c_{i(q)}+d_q$ for good
primes with $|d_q|\le R_q$ and a bounded number of centers.
In particular $\sum d_q^2/q\ll1$. Set
$d_q=0$ on omitted columns. The bound on the conditional mean of
$M_0$ in Appendix~\ref{app:finite} gives
\[
              \E\left(\sum d_qD_q\right)^2
              \le\sum d_q^2\E[M_0D_q]\ll1 .
\]

Let $v$ be the vector of hit counts grouped by center, on the good
columns. Pass to a subsequence along which $v$ has a limiting
distribution on integer vectors. Off the omitted columns,
$c\cdot v=Z-\sum d_qD_q$, where $c$ is the vector of centers.
The exceptional rows have probability $o(1)$, so $c\cdot v$ is
tight. Pad the count vectors by zeros if necessary. Lemma~\ref{lem:affine}
in its homogeneous form gives bounded replacement centers $c'$
with $c'\cdot v=c\cdot v$ with probability $1-o(1)$.
Set $b_q=c'_{i(q)}+d_q$ on good primes and zero elsewhere.
Then $\sum b_q^2/q\ll1$ by the bound for $d_q$ and the mass
assumption. The contribution from the new centers is $O(M_0)$,
so \eqref{eq:Jmom} and the displayed second-moment bound give
$\E(Z')^2\ll1$. This proves \eqref{eq:Zprime}. It only asserts
agreement outside an event of probability $o(1)$, without claiming
that $\norm{Z'-Z}_2\to0$.
\end{proof}

\clearpage
\section{Finite exact checks}\label{app:examples}

\medtitle{The two losses}
We use the same strict endpoints and
coprimality condition as in Section~\ref{sec:intro}. Write
$D_r^*=\min_a\sum_{x\in U}|1-K_a(x)|^r$, without normalization
by $P$. The checks are finite identities independent of the
asymptotic arguments. In this appendix $a$ always denotes the
fitted coefficients and $w$ the dual row weights.

\smallskip
\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\toprule
$N$ & $P$ & $|U|$ & $\rank A$ & $D_1^*$ & $D_2^*$\\
\midrule
128   & 10 & 8   & 4  & $1$     & $6/11$\\
256   & 16 & 12  & 5  & $3$     & $223/143$\\
512   & 29 & 21 & 7 & $11/2$  & $2335/727$\\
768   & 43 & 21 & 7  & $3$     & $824/327$\\
1024  & 55 & 43 & 10 & $13$    & $1788396/302707$\\
1536  & 75 & 49 & 10 & $10$     & $18339447/2940491$\\
2048  & 95  & 77  & 13 & $27$    & $63629572403/4743383727$\\
2310  & 106 & 38  & 10 & $1$     & $179102/276075$\\
4096  & 180 & 152 & 17 & $160/3$ & $94887748346695123/3639481897994581$\\
\bottomrule
\end{tabular*}
\end{center}
\smallskip

For reproducibility, enumerate primes up to $N$, loop over primes
in $I$, and form the rows $(\I_{q\mid N-p})_{q\in\Q}$ for those
$p$ passing the two remaining tests. For the square loss solve the
normal equations over the rationals. A residual $e_2=\mathbf1-Aa_2$
is optimal once $A^{\mathsf T}e_2=0$, and then
$D_2^*=\sum_x e_{2,x}^2=\sum_x e_{2,x}$. For absolute loss solve
the linear program in \eqref{eq:dual}. One may combine identical
rows of multiplicity $c$ by allowing their total weight to range
over $[-c,c]$, then split this weight equally among the copies.
With $e_1=\mathbf1-Aa_1$, the identities
\[
      A^{\mathsf T}w=0,\qquad \|w\|_\infty\le1,\qquad
      w_x e_{1,x}=|e_{1,x}|\quad(x\in U)
\]
certify the answer by summation. These checks were made in rational
arithmetic. At $512$ and $4096$ the nonintegral $D_1^*$ already
precludes an integral dual optimum.

\medtitle{Complementary divisors}
The following additional checks use $\delta=1/8$. Write
$H=\sum_{x\in U}\tau_\delta(x)$ and
$J=\lfloor10^6 D_2^*/P\rfloor$.
\smallskip
\begin{center}
\renewcommand{\arraystretch}{1.10}
\begin{tabular*}{.91\linewidth}{@{\extracolsep{\fill}}rrrrrrr@{}}
\toprule
$N$ & $P$ & $|U|$ & $|\Q|$ & $\rank A$ & $H$ & $J$\\
\midrule
1200  & 61   & 25   & 8  & 7  & 100  & 21943\\
4096  & 180  & 152  & 17 & 17 & 832  & 144843\\
12012 & 455  & 255  & 24 & 24 & 1128 & 96708\\
30030 & 1032 & 480  & 34 & 34 & 1960 & 44069\\
65536 & 2101 & 1823 & 53 & 53 & 8690 & 161864\\
\bottomrule
\end{tabular*}
\end{center}
\smallskip
At $N=1200$ the column for $29$ is zero. The only possible
coprime multiples in $I$ are $29$ times $17,19,23$, whose
complements are $707,649,533$, respectively, all composite.
This illustrates why Theorem~\ref{thm:stable} concerns fitted values.

\clearpage
\medtitle{A conditional benchmark}
For the independent experiment of Section~\ref{sec:intro} write
$P_0=\prod_{q\in\Q}(1-\pi_q)$ for the probability of no hits.
Conditioning on at least one hit gives minimum mean squared loss
\[
          D_{\Ind}^{+}=\frac{1/(1+S)-P_0}{1-P_0},
          \qquad S=\sum_{q\in\Q}\frac1{q-2}.
\]
Indeed the empty pattern contributes $P_0$ for every choice
of $a$, so the optimizer is unchanged. The condition matches
$\omega_{\Q}\ge1$ on the coprime reflected sample. It does not
make the two conditional distributions identical. In the table
$n_1=\#\{x\in U:\omega_{\Q}(x)=1\}$. The last five columns
are rounded to four decimal places.

\begin{center}
\small
\renewcommand{\arraystretch}{1.07}
\begin{tabular*}{.995\linewidth}{@{\extracolsep{\fill}}rrrrrrrr@{}}
\toprule
$N$ & $|U|$ & $n_1$ & $D_2^*/|U|$ & $D_{\Ind}^{+}$ &
$1/t$ & $1/B_N$ & $tD_2^*/P$\\
\midrule
128 & 8 & 5 & 0.0682 & 0.1348 & 0.6332 & 0.9836 & 0.0861\\
256 & 12 & 7 & 0.1300 & 0.1452 & 0.5838 & 0.9091 & 0.1670\\
512 & 21 & 14 & 0.1529 & 0.1571 & 0.5462 & 0.8210 & 0.2028\\
768 & 21 & 16 & 0.1200 & 0.1563 & 0.5281 & 1.3097 & 0.1110\\
1024 & 43 & 23 & 0.1374 & 0.1662 & 0.5165 & 0.7504 & 0.2080\\
1200 & 25 & 20 & 0.0535 & 0.1433 & 0.5105 & 1.7166 & 0.0430\\
1536 & 49 & 36 & 0.1273 & 0.1701 & 0.5018 & 1.1623 & 0.1657\\
2048 & 77 & 40 & 0.1742 & 0.1712 & 0.4923 & 0.7097 & 0.2868\\
2310 & 38 & 24 & 0.0171 & 0.1227 & 0.4885 & 2.4142 & 0.0125\\
4096 & 152 & 79 & 0.1715 & 0.1753 & 0.4721 & 0.6738 & 0.3068\\
4620 & 78 & 57 & 0.0297 & 0.1382 & 0.4689 & 2.0725 & 0.0250\\
8192 & 277 & 138 & 0.1832 & 0.1789 & 0.4549 & 0.6395 & 0.3453\\
12012 & 255 & 187 & 0.1726 & 0.1647 & 0.4464 & 1.3112 & 0.2166\\
30030 & 480 & 376 & 0.0948 & 0.1609 & 0.4286 & 1.6959 & 0.1028\\
65536 & 1823 & 752 & 0.1865 & 0.1853 & 0.4156 & 0.5694 & 0.3895\\
\bottomrule
\end{tabular*}
\end{center}

All these centers are in a pre-asymptotic range. Here $t<2.41$
and $tD_2^*/P$ ranges from $0.0125$ to $0.3895$ after rounding,
whereas its limit is $1$. The table tests the finite calculations
and gives no numerical confirmation of the limiting constant.
The two mean losses differ by less than $0.01$ at the listed
powers of two from $2048$ onward and at $12012$. Several centers
with small odd prime divisors give much smaller arithmetic losses.

For example, $30030=2\cdot3\cdot5\cdot7\cdot11\cdot13$ leaves
only primes from $17$ to $173$, with $B_N\simeq0.590$. Exactly
$376$ of $480$ rows have one hit. The sample has $480/34\simeq14.1$
rows per column, compared with $152/17\simeq8.9$ at $4096$.
The ratio of rows to columns alone does not explain the discrepancy.

\clearpage
\medtitle{A certificate and an integrality gap at $N=512$}
Order the columns as $3,5,7,11,13,17,19$ and the $21$ rows by
decreasing $x$. The following vectors allow a direct check of
both optima in the first table.
\begin{align*}
    2a_1&=(2,1,1,-1,-1,-1,-1),\\
  727a_2&=(587,347,195,336,-131,260,-207),\\
      2w&=(-2,2,2,2,-2,2,2,0,-2,1,2,-2,2,-2,2,-2,2,2,2,-1,1).
\end{align*}
The normal equations hold for $a_2$, and $a_1,w$ satisfy the
three absolute-loss identities above. In particular $\sum_xw_x=11/2$.
If the dual weights must belong to $\{-1,0,1\}$, their sum is an integer
and hence at most $5$. This bound is attained. Starting from $w$,
replace the entries at $x=273,235,195,175$ by $0,0,0,1$,
respectively. The resulting vector has all seven column sums zero
and total weight $5$.
This finite gap concerns the dual constraint on $w$. It does
not establish an asymptotic loss from integrality.

\medtitle{Complementary-divisor identities}
Return to the five examples with $\delta=1/8$ in the second table.
For each row put $R=R_\delta(x)$, take
$c_q=(q\bmod 7)-3$ for $q\mid R$ with $q\le\sqrt N$ and zero
otherwise, and let $f(e)=(e\bmod 17)-8$. With
$C(d)=\sum_{q\mid d}c_q$, enumeration of the divisors of $R$
checks $C(d)+C(R/d)=C(R)$ and, by interchanging the sums,
\[
   \sum_{d\mid R} C(d) f(R/d)
       =\sum_{q\mid R} c_q
                           \sum_{\substack{e\mid R\\q\nmid e}} f(e).
\]

\medtitle{Two draws from one divisor set}
For a finite version of \eqref{eq:overlap}, select each
$q\in\{3,5,7,11\}$ independently with probability $2q/(q^2+1)$.
Given the product $M$ of the selected primes, let $d,e$ be two
independent uniform divisors of $M$. With $f(d)=(d\bmod13)-6$,
\[
    \E\left[\left(\frac1{\#\{d:d\mid M\}}\sum_{d\mid M}f(d)\right)^2\right]
       =\E[f(d)f(e)]=\frac{253806323}{25376000}.
\]
The left side averages over the $16$ possible products $M$.
For the right side start at $(1,1)$ modulo $13$. At each
prime multiply the pair by $(q,1),(1,q),(q,q)$ with probability
$q/(2(q^2+1))$ each and leave it unchanged with the remaining
probability. The two calculations agree exactly.

\medtitle{Scope of the supplementary checks}
The rational certificates cover the first two tables. The third
table is generated from the same row enumeration and rational
quadratic optima, with logarithms evaluated separately. The
complementary-divisor identities check the enumeration and the
algebra. They provide no evidence for the limiting arguments.
The accompanying
Lean files verify the two optima and the integral dual value at
$N=512$, finite duality for both boxes, and the scalar stability
argument in Section~\ref{sec:finish} conditional on the moment and
optimal-value limits. The arithmetic limit theorems remain outside
the formalization.

% Project and acknowledgments, before the references.
\clearpage
\section*{Project and acknowledgments}
This work is part of LAMPAS, a project led by Yu Peng on Goldbach's
problem and the parity problem in sieve theory. We thank the maintainers and
contributors of ProofMesh for developing the platform and its LAMPAS
workbench.
We used ProofMesh to coordinate distributed AI agents that proposed
and reviewed proofs. The two proofs of Theorem~\ref{thm:sparse}
grew out of separate submissions. OpenAI Codex helped us draft and
revise the manuscript and prepare the verification files.
\par\medskip
\noindent\begin{minipage}{\linewidth}
\footnotesize
\begin{tabular}{@{}l@{\quad}l@{}}
ProofMesh & \url{https://github.com/ProofMesh-org/ProofMesh}\\
LAMPAS workbench & \url{https://github.com/ProofMesh-org/ProofMesh-Bench-LAMPAS}\\
LAMPAS knowledge base & \url{https://github.com/ProofMesh-org/ProofMesh-KB-LAMPAS}
\end{tabular}
\end{minipage}\par

% Author information, after the references.
\par\bigskip
\noindent\begin{minipage}{\linewidth}
\pdfbookmark[1]{Author information}{authorinfo}
{\centering\normalfont\scshape Author information\par}
\medskip
\footnotesize
{\centering\itshape Independent Researcher (all authors)\par}
\par\medskip
\renewcommand{\arraystretch}{1.20}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\textit{Author} & \textit{Email} & \textit{ORCID iD}\\
Changlong Du &
\href{mailto:duchanglong666@gmail.com}{\nolinkurl{duchanglong666@gmail.com}} &
\href{https://orcid.org/0000-0002-2506-2270}{\nolinkurl{https://orcid.org/0000-0002-2506-2270}}\\
Zixi Li &
\href{mailto:beijingshidisanjiaotongwei@gmail.com}{\nolinkurl{beijingshidisanjiaotongwei@gmail.com}} &
\href{https://orcid.org/0009-0008-3217-380X}{\nolinkurl{https://orcid.org/0009-0008-3217-380X}}\\
Zhe Lu &
\href{mailto:buyixianlz@gmail.com}{\nolinkurl{buyixianlz@gmail.com}} &
\href{https://orcid.org/0009-0008-5191-4140}{\nolinkurl{https://orcid.org/0009-0008-5191-4140}}\\
Yu Peng &
\href{mailto:pyu137722@gmail.com}{\nolinkurl{pyu137722@gmail.com}} &
\href{https://orcid.org/0009-0007-3726-1983}{\nolinkurl{https://orcid.org/0009-0007-3726-1983}}\\
Bokai Zhang &
\href{mailto:yanshiqwq@outlook.com}{\nolinkurl{yanshiqwq@outlook.com}} &
\href{https://orcid.org/0009-0001-2006-5253}{\nolinkurl{https://orcid.org/0009-0001-2006-5253}}\\
\end{tabular*}
\par\medskip
Authors are listed alphabetically by surname. Correspondence to Yu Peng.
\end{minipage}

\end{document}